\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,upref,booktabs,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Local rigidity of eight-point BKP multiforms and uniqueness for lattice KP: a variational classification of consistent cube equations},
  pdfauthor={Kristoffer Josefsson}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\K}{\mathbb{K}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Ob}{\operatorname{Ob}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\dist}{\operatorname{dist}}

\title{Local rigidity of eight-point BKP multiforms\\
and uniqueness for lattice KP:\\[4pt]
{\Large a variational classification of consistent cube equations}}
\author{Kristoffer Josefsson\thanks{Lean~4 formalization: \url{https://github.com/kejace/vbkp-lagrangian-multiforms}.}}
\date{13 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We study local holomorphic single-field Lagrangian $3$-forms for the eight-point discrete BKP (Miwa) equation, the six-point discrete KP (octahedron) equation, and five standard families of four-dimensionally consistent multiaffine three-cube equations over $\C$, without any polynomial, rational, or logarithmic ansatz.

For the eight-point BKP equation (and every consistent system of Miwa-type quadrics), we establish rigidity under three local variational tests:
\textup{(1)} near every torus point ($\tau_v \neq 0$) of the smooth $11$-dimensional main chart of the four-cube variety $V^\circ_{\mathrm{BKP}} \subset \C^{16}$, every holomorphic eight-point $3$-form satisfying the sixteen ambient corner equations is trivial ($L = d_h m + c + R$ with $R_f \in (Q_f)^2$);
\textup{(2)} near any constant regular solution on $\Z^3$, every autonomous holomorphic eight-point density whose $27$-point planar Euler--Lagrange equation vanishes on the local $19$-dimensional three-dimensional solution germ is a three-dimensional total divergence plus a constant plus a constraint square;
\textup{(3)} assuming \emph{only} on-shell closure $\sum_f \varepsilon_f \ell_f \circ \pi_f = C$ on a nonempty Zariski-open subset $U_{\mathrm{cl}} \subset V^\circ_{\mathrm{BKP}}$, every holomorphic eight-point $3$-form is locally exact modulo constants, and literally exact when $C = 0$.
The closure-only obstruction arises from $3$-dimensional intersections of opposite-face cotangent spaces, and is overcome via Tor-independence of opposite-face linear ideals ($I_{\mathrm{obs}} \subset J_l^2$), strict $R$-linearity of the projected dual first prolongation, two exact characteristic-$0$ finite-degree computations, and a first-order holomorphic system extracted from third ambient derivatives.

For the six-point octahedron quadric, a one-dimensional cell class of triangle-additive derivatives exists if and only if the quadric is homogeneous; on the four-cube homogeneous KP variety $V_{\mathrm{KP}} \subset \C^{14}$, every holomorphic corner solution near any torus point is a unique global scalar multiple of the dilogarithm $3$-form modulo exact $2$-face coboundaries, constants, and constraint squares.
Finally, across the five consistent cube families (Miwa, Schwarzian BKP, edge quadrics, rank-one linear forms, and quartic binomials), no corner-equation solution has a nonzero normalized on-shell class: edge quadrics are eliminated at every regular point by a strictly diagonal $8\times 8$ gluing matrix, while all nonzero classes on the linear census lines and six mixed binomials are strictly of Lagrange-multiplier type.
\end{abstract}

\section{Introduction}\label{sec:intro}

The Lagrangian multiform (or pluri-Lagrangian) principle, introduced by Lobb and Nijhoff~\cite{LN09a} alongside the multidimensional-consistency framework~\cite{ABS03,BS10} and extended to three-dimensional lattices by Lobb, Nijhoff, and Quispel~\cite{LNQ09}, asks for a discrete $k$-form whose action is stationary on every $k$-dimensional lattice hypersurface and closed on solutions.
In~\cite[\S 3, (3.18)]{LNQ09}, Lobb, Nijhoff, and Quispel constructed an explicit dilogarithm Lagrangian $3$-form for the six-point discrete KP (Hirota--Miwa / octahedron) equation~\cite{Hir81} and asked whether eight-point equations of BKP type~\cite{Miw82,DJM83} admit an analogous Lagrangian $3$-form.
Subsequent developments established the pluri-Lagrangian corner-equation formalism for linear and discrete KP systems~\cite{BS15,BPS15}, variational-symmetry constructions of Lagrangian multiforms~\cite{SNC20}, Lagrangian $3$-forms for the Darboux system and KP hierarchy~\cite{Nij22}, and continuous or semi-discrete multiforms for dispersionless and Darboux-integrable equations~\cite{FV25,XFP26}.

In this paper we analyze the local single-field eight-point problem for the discrete BKP (Miwa) equation
\begin{equation}\label{eq:bkp}
  Q_{\mathrm{BKP}}(\tau)
  = \tau\,\tau_{123} - \tau_1\tau_{23} + \tau_2\tau_{13} - \tau_3\tau_{12} = 0
\end{equation}
and its consistent cube companions, without any ansatz on the functional form of the Lagrangian density.
Note that requiring the Euler--Lagrange equations to vanish identically on a given local solution germ is weaker than full variational equivalence (which asks for stationarity to reproduce the equation of motion); hence local nonexistence under this weaker condition excludes all stronger multiform formulations on the same stencil and domain.

For lattice BKP we prove local rigidity under three distinct tests:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Four-cube corner equations} (Theorem~\ref{thm:bkp-nogo}): near any torus point of the smooth $11$-dimensional main chart $V^\circ_{\mathrm{BKP}} \subset \C^{16}$ (and for any consistent system of Miwa-type quadrics with all sixteen star charts), every holomorphic eight-point $3$-form satisfying the sixteen corner equations on $V^\circ_{\mathrm{BKP}}$ has the trivial form $L_f = (d_h m)_f + c_f + R_f$ with $R_f \in (Q_f)^2$.
  \item \emph{Three-dimensional planar Euler--Lagrange equation} (Theorem~\ref{thm:planar-el-3d}): near any constant regular solution $x \equiv b \neq 0$ on $\Z^3$, every autonomous holomorphic eight-point density $L$ whose $27$-point planar Euler--Lagrange equation vanishes identically on the local $19$-dimensional three-dimensional solution germ is a three-dimensional total divergence $\Delta_1 A + \Delta_2 B + \Delta_3 C$ plus a constant plus $g\,Q_{\mathrm{BKP}}^2$. This test uses no four-dimensional closure hypothesis.
  \item \emph{On-shell closure alone} (Theorem~\ref{thm:conjh}): dropping all Euler--Lagrange equations and assuming only $\sum_f \varepsilon_f \ell_f \circ \pi_f = C$ on a nonempty Zariski-open neighbourhood $U_{\mathrm{cl}} \subset V^\circ_{\mathrm{BKP}}$, every holomorphic eight-point $3$-form is locally exact modulo constants ($\ell_f = b_f + (d_h m)_f|_{W_f}$ with $\sum_f \varepsilon_f b_f = C$), and literally exact when $C = 0$.
\end{enumerate}

The closure-only theorem confronts a genuinely different geometric obstruction from the corner and planar Euler--Lagrange problems.
After separation to a single cube, the cell symbol cohomology vanishes in every degree $d \ge 2$ (Lemma~\ref{lem:universal-symbol}), reducing all-orders rigidity to a finite degree-$2$ rank check and a first-order cell obstruction matrix $\Ob(H)$.
For closure alone, opposite $3$-faces of the four-cube share no vertex yet their cotangent pullbacks $F_f, F_{\bar f} \subset T^*_a V$ ($\dim F_f = 7$ in $\C^{11}$) intersect in a $3$-dimensional space $U_l = F_f \cap F_{\bar f}$, generating four $\Sym^d(\C^3)$ families of symbol-level closed cochains.
At a generic rational witness $a^*$, the full symbol cohomology $M_d$ has dimensions $0, 18, 36, 60, 88, \dots$ for $d \ge 2$ (with $16$ of the $18$ cubics coming from the opposite pairs, and $\dim M_d = 4\binom{d+2}{2} - 24$ for all $d \ge 4$).
No principal-symbol vanishing argument can therefore settle closure-only rigidity.
We resolve this by passing to the graded dual module $M^\vee$ over $R = \Sym(T_a V)$: Tor-independence of opposite-face linear ideals yields $I_{\mathrm{obs}} = \bigcap_f I_f \subset J_l^2$, making the projected dual first-prolongation map $\phi \circ \delta_1^\vee : I_{\mathrm{obs}} \to \bigoplus_{l=1}^4 R/J_l$ strictly $R$-linear and surjective onto $\im\phi$ in all degrees $d \ge 4$.
Combined with two exact rank bounds on fifth-order jets ($E_{\mathrm{cl}}(5,4) = 0$) and a first-order holomorphic system extracted from third ambient derivatives, this yields local holomorphic exactness on a single Zariski-open neighbourhood $U_{\mathrm{cl}} \ni a^*$.

Applying the same cell and gluing machinery to the six-point octahedron equation and across five families of four-dimensionally consistent multiaffine cube equations yields two companion results:
\begin{itemize}
  \item \emph{Four-cube KP uniqueness} (Theorems~\ref{thm:miwa-oct} and~\ref{thm:kp-4cube}): on the six-point octahedron quadric $c_0 X_0 X_5 + c_1 X_1 X_4 + c_2 X_2 X_3 = c$ ($c_i \neq 0$), a one-dimensional cell class of triangle-additive derivatives exists if and only if $c = 0$; on the four-cube homogeneous KP variety $V_{\mathrm{KP}} \subset \C^{14}$, every holomorphic corner solution near any torus point is a unique global scalar multiple (shared by all eight faces of the germ) of the dilogarithm $3$-form modulo exact $2$-face coboundaries, constants, and constraint squares.
  \item \emph{Variational classification across consistent cube families} (Theorem~\ref{thm:cube-census}): for the corner equations on the indicated regular loci of the five cube families (Miwa, Schwarzian BKP generically, edge quadrics $E(1,r,0)$ for every $r \neq 0$ and $E(1,-1,1)$, rank-one linear forms, and quartic binomials), no family admits an eight-point Lagrangian $3$-form with nonzero normalized on-shell cohomology class.
  For the edge quadrics, the unique one-cube cell class is eliminated at every regular point by eight explicit antisymmetric gluing functionals yielding a strictly diagonal $8\times 8$ matrix, while all nonzero classes on the linear census lines and six mixed binomials are strictly of Lagrange-multiplier type.
\end{itemize}

\paragraph{Formal verification.}
The accompanying Lean~4 development verifies all algebraic, formal-series, and local holomorphic witness theorems in pure Mathlib without unproved placeholders or trusted external evaluation, using only propositional extensionality, classical choice, and quotient soundness as foundational axioms.
In particular, it proves holomorphic four-cube off-shell stencil exactness (Proposition~\ref{prop:stencil}), holomorphic Miwa rank-$3$ cell rigidity (Theorem~\ref{thm:miwa-oct}), holomorphic BKP eight-point corner rigidity and strictly three-dimensional planar Euler--Lagrange rigidity at the constant torus point (Theorems~\ref{thm:bkp-nogo} and~\ref{thm:planar-el-3d}), holomorphic four-cube KP uniqueness at the specified rational torus point assuming holomorphic reference densities realizing the required derivative classes (the single-point instance of Theorem~\ref{thm:kp-4cube}), and—at the rational witness $a^*$ of Theorem~\ref{thm:conjh}—both all sixteen holomorphic BKP star charts and unconditional local holomorphic closure-only exactness (modulo face constants for constant closure and literally for zero closure, via kernel-checked modular minors, prolongation by differentiation, and a convergent radial first-order linear system); it also verifies the coupled-cubic injectivity criterion, codimension-$\ge 2$ non-divisoriality of the proportionality minors on a representative shared square in one star chart (the symmetry union over all $24$ shared squares being a paper argument), the rank-drop sharpness witness at $\tau_v \equiv 1$, and height-one discrete-valuation-ring pole removal of Proposition~\ref{prop:coupled-cubic-pole}.
Extensions to arbitrary regular base points or a Zariski-open neighbourhood of $a^*$, as well as exact graded-module checks, remain marked \textup{(paper proof)} or \textup{(computation)}, respectively. The Lean~4 formalization is publicly available at \mbox{\url{https://github.com/kejace/vbkp-lagrangian-multiforms}}.

\section{Consistent cube families, varieties, and star charts}\label{sec:setup}

\subsection{Combinatorics of the three-cube and four-cube}
Label the vertices of the elementary three-cube $\{0,1\}^3$ by slots $0,\dots,7$ via binary coordinates:
\[
  0=000,\quad 1=100,\quad 2=010,\quad 3=001,\quad
  4=110,\quad 5=101,\quad 6=011,\quad 7=111,
\]
with antipode $\bar s = 7 - s$.
Label the $16$ vertices of the four-cube $\{0,1\}^4$ by subsets $I \subseteq \{1,2,3,4\}$ (equivalently decimal bitmasks $v = \sum_{d \in I} 2^{d-1} \in \{0,\dots,15\}$), with Hamming weight $|v| = |I|$.
Note that in the three-cube slot table, slots $3$ and $4$ correspond to decimal bitmasks $4$ and $3$ respectively; throughout, subset subscripts denote coordinate directions, and decimal bitmask pairs are always labelled explicitly.

The four-cube has eight $3$-faces $f = 2(l-1) + s \in \{0,\dots,7\}$, where $l \in \{1,2,3,4\}$ is the omitted coordinate direction and $s \in \{0,1\}$ selects the lower or upper face, with standard boundary orientation
\[
  \varepsilon_f = (-1)^{l-1} (2s - 1),
\]
giving the sign vector $(-1,+1,+1,-1,-1,+1,+1,-1)$ for $f = 0,\dots,7$.
On each $3$-face $f$, the three remaining directions $j < k < m$ are placed in increasing order onto slots $0,\dots,7$, and $3$-form densities $L_f$ are oriented in this increasing order (negating under orientation reversal).
The four-cube has $24$ two-faces $\sigma$; within a containing $3$-face $f$, fixing local direction $j \in \{1,2,3\}$ to side $t \in \{0,1\}$ gives induced incidence sign $e_{f\sigma} = (-1)^{j-1}(2t-1)$, so the two $3$-faces $f, g$ sharing $\sigma$ satisfy $\varepsilon_f e_{f\sigma} + \varepsilon_g e_{g\sigma} = 0$.

\subsection{Consistent multiaffine cube families}
\begin{definition}[Consistent multiaffine cube equation]\label{def:consistent}
A \emph{multiaffine cube polynomial} is a polynomial $R(X_0,\dots,X_7) \in \C[X_0,\dots,X_7]$ of degree at most $1$ in each variable.
It has \emph{full support} if all eight partial derivatives $\partial_{X_s} R$ are nonzero polynomials.
It is \emph{four-dimensionally consistent} (in the autonomous ordered sense) if, placing $R = 0$ on all eight $3$-faces of $\{0,1\}^4$ with generic initial data $\{x_I : |I| \le 2\}$, the four lower faces uniquely determine the four weight-$3$ values $x_{ijk}$ and the four upper faces yield the same rational expression for $x_{1234}$.
\end{definition}

We investigate the following five irreducible full-support families of four-dimensionally consistent multiaffine cube equations (cf.~\cite{Miw82,DJM83,KS02,TW08}):
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Miwa-type quadrics~\cite{Miw82,DJM83}:} $M_r = X_0 X_7 + r(X_1 X_6 - X_2 X_5 + X_3 X_4)$ ($r \neq 0$), including lattice BKP ($r = -1$); at the cell level and for conditional consistent systems we also treat general Miwa quadrics $\sum_P c_P X_v X_{\bar v} - c$ ($c_P \neq 0$);
  \item \emph{Schwarzian BKP~\cite{KS02}} (untwisted): $(X_1 - X_3)(X_2 - X_7)(X_5 - X_4)(X_6 - X_0) - (X_3 - X_2)(X_7 - X_1)(X_0 - X_5)(X_4 - X_6) = 0$;
  \item \emph{Edge quadrics:} $E(1,r,0) = (X_0 + r X_2)(r X_7 + X_5) - (X_1 + r X_4)(X_3 + r X_6)$ ($r \neq 0$) and $E(1,-1,1) = (X_0 - X_2 + 1)(-X_7 + X_5 + 1) - (X_1 - X_4 + 1)(X_3 - X_6 + 1)$;
  \item \emph{Rank-one linear forms:} $\ell_{p,q,r} = X_0 + p X_1 + q X_2 + r X_3 + pq X_4 + pr X_5 + qr X_6 + pqr X_7$ ($pqr \neq 0$) and their essential affine shifts $\ell_{p,q,r} + 1$ when $(1+p)(1+q)(1+r) = 0$ (otherwise a constant shift is removable by a common translation);
  \item \emph{Quartic binomials:} $B_A(\kappa) = \prod_{v \in A} X_v - \kappa \prod_{v \notin A} X_v$ ($\kappa \neq 0$) for the six mixed $4$-subsets $A \in \{0167, 0257, 0347, 1457, 2467, 3567\}$ and the symmetric subset $A = 1237$.
\end{enumerate}
For M\"obius level-twists of Schwarzian BKP (acting by $g^{-1}$ at slot $0$ and $g$ at slot $7$), the four-cube vertex-level change of variables $(g^{-1}, 1, 1, g, g)$ by weight reduces the twisted equations to the untwisted equation away from poles and nonunit clearing factors, preserving face ideals, ideal squares, and $2$-face supports.

\subsection{The four-cube BKP variety and star charts}
Let $V_{\mathrm{BKP}} \subset \C^{16}$ be the zero locus of the eight face equations $Q_f(x|_f) = 0$ obtained from~\eqref{eq:bkp}.
On the $11$-star chart at vertex $\varnothing$ (free coordinates $x_I$ with $|I| \le 2$, $x_\varnothing \neq 0$), solving the four lower faces and one upper face (with a nonzero weight-$1$ pivot) gives
\begin{equation}\label{eq:bkp-chart}
  x_{ijk} = \frac{x_i x_{jk} - x_j x_{ik} + x_k x_{ij}}{x_\varnothing}, \qquad
  x_{1234} = \frac{x_{12} x_{34} - x_{13} x_{24} + x_{14} x_{23}}{x_\varnothing}.
\end{equation}
All eight BKP face equations vanish identically on~\eqref{eq:bkp-chart}.
Let $V^\circ_{\mathrm{BKP}}$ denote the smooth $11$-dimensional open torus locus on the closure of this graph where all sixteen coordinates $\tau_v \neq 0$.
At any vertex $v$ of $V^\circ_{\mathrm{BKP}}$, the four incident face equations pivot on the four distance-$3$ vertices from $v$ (one each), and an opposite face pivots on the distance-$4$ vertex; the resulting $5\times 5$ Jacobian minor is triangular with nonzero slope product, so all sixteen star charts exist and every face projection $\pi_f : V^\circ_{\mathrm{BKP}} \to W_f$ is a submersion.

\begin{remark}[An extra $8$-dimensional component of $V_{\mathrm{BKP}}$ (paper proof)]\label{rem:extra-comp}
The full variety $V_{\mathrm{BKP}}$ is reducible: the $8$-dimensional coordinate subspace $V_{\mathrm{even}} := \{x_v = 0 \text{ for all } |v| \text{ even}\}$ lies in $V_{\mathrm{BKP}}$.
At $x_1 = x_{234} = 1$ with all other coordinates zero, the eight face gradients on the eight even columns are signed standard basis vectors in distinct columns, proving generic Jacobian rank $8$ and hence a separate component.
Near a generic point of $V_{\mathrm{even}}$, setting $L_f = x_e^2$ for one even vertex $e \in f$ and $L_g = 0$ for $g \neq f$ satisfies all sixteen corner equations on $V_{\mathrm{even}}$, while its quadratic part $x_e^2$ does not lie in the span of the squared face normals (which form a basis of the even covectors, none proportional to $dx_e$).
Thus nonexistence requires a base point on the regular main chart $V^\circ_{\mathrm{BKP}}$.
\end{remark}

\section{Lagrangian 3-forms, stencil exactness, and constraint squares}\label{sec:cohomology}

\begin{definition}[Local eight-point $3$-form and pluri-Lagrangian tests]\label{def:3form}
Let $V \subset \C^{16}$ be a smooth $11$-dimensional local solution germ of a consistent cube system $Q_f = 0$ ($f = 0,\dots,7$) near a \emph{regular point} $x^* \in V$, meaning that all eight slopes $n_{f,s} = \partial_{X_s} Q_f(x^*|_f)$ are nonzero on every face and all sixteen star charts exist near $x^*$ (so each face projection $\pi_f : V \to W_f := \{Q_f = 0\}$ is a submersion).
A local \emph{eight-point $3$-form} near $x^*$ is a tuple $L = (L_f)_{f=0}^7$ of holomorphic (or formal) germs $L_f$ on polydisc neighbourhoods of $x^*|_f \in \C^8$, with four-cube action $S := \sum_{f=0}^7 \varepsilon_f L_f(x|_f)$.
A $3$-form is \emph{autonomous} if $L_{2(l-1)} = L_{2(l-1)+1}$ as functions of the eight ordered face slots for each $l \in \{1,2,3,4\}$.
Following~\cite{LNQ09,BPS15,Nij22}, we consider:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{On-shell closure:} $S|_V \equiv \mathrm{const}$;
  \item \emph{Corner equations:} $\partial_{x_v} S|_V \equiv 0$ for all $16$ vertices $v \in \{0,1\}^4$;
  \item \emph{Double zero:} $S - S(x^*) \in I_V^2$, where $I_V = (Q_f : f = 0,\dots,7)$;
  \item \emph{Normal nondegeneracy:} assuming \textup{(ii)}, $\rank \Hess(S)(x^*) = \operatorname{codim} V = 5$ (which is sufficient for the corner equations to cut out $V$ locally by the implicit function theorem).
\end{enumerate}
\end{definition}

\begin{proposition}[Four-cube off-shell stencil exactness (paper proof)]\label{prop:stencil}
Let $C^p = \bigoplus_{\dim g = p} \C[[x_g]]$ be the off-shell cubical cochain complex of the four-cube in centered vertex deviations $x_g$, with differential $d_h$ given by the signed sum of coordinate-projection pullbacks.
Then $H^p(C^\bullet) = 0$ for $1 \le p \le 3$ and $H^0(C^\bullet) = \C$.
In particular, if $M = (M_f)$ satisfies $\sum_f \varepsilon_f M_f \equiv C$ off-shell, then $M = d_h m + b$ for a $2$-cochain $m = (m_\sigma)$ of $2$-face series and constants $b = (b_f)$ with $\sum_f \varepsilon_f b_f = C$.
The same holds for polynomials of bounded degree and for convergent power series on compatible polydiscs.
\end{proposition}
\begin{proof}
Subtract a constant cochain $b$ with $\sum_f \varepsilon_f b_f = C$.
Since $d_h$ preserves monomials, $C^\bullet$ splits as a direct product over monomials $\mu$ (direct sum for polynomials) of subcomplexes $C^\bullet(\mu) = \bigoplus_{g \supseteq \operatorname{supp}\mu} \C \cdot \mu$.
For $\mu = 1$, $C^\bullet(1)$ is the cellular cochain complex of the four-cube, with $H^0 = \C$ and $H^p = 0$ ($p \ge 1$).
For any nonconstant monomial $\mu$, let $K(\mu)$ be the smallest face containing $\operatorname{supp}\mu$ ($\dim K(\mu) = k$).
If $k = 4$, $C^\bullet(\mu) = \C$ sits in degree $4$ only.
If $k \le 3$, ordering the $4 - k$ releasable directions identifies $C^\bullet(\mu)$ (after sign rescaling) with exterior multiplication by a vector of $\pm 1$ entries; contracting against a dual coordinate covector gives a homotopy $d_h h + h d_h = \mathrm{id}$ with coefficients in $\{0, \pm 1\}$.
Because each monomial is reassigned among finitely many faces with uniformly bounded coefficients, absolute convergence is preserved on smaller compatible polydiscs.
\end{proof}

\begin{definition}[Solutions, trivial forms, multiplier classes, and ambient complexes]\label{def:sol-triv-mult}
Near a regular point $x^* \in V$, let $A^\bullet$ be the cubical cochain complex of holomorphic germs on faces of $\{0,1\}^4$, let $I^\bullet \subset A^\bullet$ be the subcomplex with $I^p = 0$ for $p \le 2$, $I^3 = \bigoplus_{f=0}^7 (Q_f)$, and $I^4 = (Q_f : f = 0,\dots,7)$, and let $I^{[2]} \subset I^\bullet$ denote the subcomplex of termwise ideal squares ($(I^{[2]})^3 = \bigoplus_f (Q_f)^2$, $(I^{[2]})^4 = (I^4)^2$).
Define the spaces of local eight-point $3$-forms:
\begin{align*}
  \mathrm{Sol}  &:= \big\{L : \partial_v S|_V = 0\ \text{for all } v \in \{0,1\}^4\big\}, \\
  \mathrm{Triv} &:= \big\{d_h m + b + R : m_\sigma \text{ a $2$-face germ},\ b_f \in \C,\ R_f \in (Q_f)^2\big\}, \\
  \mathrm{Mult} &:= \big\{L \in \mathrm{Sol} : \exists\, m, b\ \text{such that } L_f|_{W_f} = (d_h m + b)_f|_{W_f}\ \forall f\big\}.
\end{align*}
Thus $\mathrm{Triv} \subseteq \mathrm{Mult} \subseteq \mathrm{Sol}$.
For $L \in \mathrm{Sol}$, the action $S|_V$ is constant; setting $b_f := L_f(x^*|_f)$ gives $d_h(L - b)|_V = 0$, defining the normalized on-shell cohomology class $\Phi(L) := [(L_f - b_f)|_{W_f}] \in H^3(A^\bullet / I^\bullet)$.
\end{definition}

\begin{proposition}[Cohomological exact sequence (paper proof)]\label{prop:exact-seq}
The normalized on-shell map $\Phi : \mathrm{Sol} \to H^3(A^\bullet/I^\bullet)$ is independent of the choice of constants with the same signed sum and induces a short exact sequence
\[
  0 \longrightarrow \mathrm{Mult}/\mathrm{Triv}
    \longrightarrow \mathrm{Sol}/\mathrm{Triv}
    \xrightarrow{\ \Phi\ } \ker\big(\partial : H^3(A^\bullet/I^\bullet) \to H^4(I^\bullet/I^{[2]})\big)
    \longrightarrow 0.
\]
Every class in $\mathrm{Mult}/\mathrm{Triv}$ has a representative $L_f = g_f Q_f$, whose corner equations reduce to $\sum_f \varepsilon_f \lambda_f\, dQ_f = 0$ on $V$ where $\lambda_f = (g_f|_{W_f}) \circ \pi_f$.
\end{proposition}
\begin{proof}
Any two constant tuples with the same signed sum differ by a closed constant cochain, which is exact in $A^\bullet$ by Proposition~\ref{prop:stencil}.
Clearly $\Phi(\mathrm{Triv}) = 0$ and $\ker\Phi = \mathrm{Mult}$.
For the image, consider the short exact sequence of complexes $0 \to I^\bullet/I^{[2]} \to A^\bullet/I^{[2]} \to A^\bullet/I^\bullet \to 0$.
A cocycle $[\ell] \in H^3(A^\bullet/I^\bullet)$ lifts to an ambient $3$-cochain $L$ with $d_h L \in I^4$, and $\partial[\ell] = 0$ in $H^4(I^\bullet/I^{[2]})$ if and only if subtracting some $R \in I^3$ yields $d_h(L - R) \in (I^4)^2$.
In local coordinates $(u,t)$ on $\C^{16}$ with $V = \{t = 0\}$, since the triangular minor of Section~\ref{sec:setup} identifies $I^4$ with the ideal of $V$, membership $S \in (I^4)^2$ is equivalent to $S|_V = 0$ and $\partial_v S|_V = 0$ for all $v$, i.e.\ $L - R \in \mathrm{Sol}$ with normalized restriction $[\ell]$.
Finally, for $L \in \mathrm{Mult}$, subtracting $d_h m + b \in \mathrm{Triv}$ gives $L_f|_{W_f} = 0$, so smooth division by $Q_f$ yields $L_f = g_f Q_f$ and $\partial_v S|_V = \sum_{f \ni v} \varepsilon_f (g_f \circ \pi_f)\,\partial_v Q_f|_V$.
\end{proof}

\begin{proposition}[Generic constraint squares at a fixed regular point (paper proof)]\label{prop:squares}
Every constraint-square cochain $L_f = h_f Q_f^2 \in \mathrm{Triv}$ satisfies \textup{(i)}--\textup{(iii)} identically.
At any fixed regular point $x^* \in V$, there is a nonempty Zariski-open set of constant weights $(h_f) \in \C^8$ for which $\rank \Hess(\sum_f \varepsilon_f h_f Q_f^2)(x^*) = 5 = \operatorname{codim} V$, so condition~\textup{(iv)} holds locally.
\end{proposition}
\begin{proof}
Let $J$ be the $8 \times 16$ Jacobian matrix with rows $dQ_f(x^*)$ and $D = \operatorname{diag}(\varepsilon_f h_f)$.
Then $\Hess(S)(x^*) = 2 J^t D J$.
Because $V$ is smooth of codimension $5$ at $x^*$, $J$ has five linearly independent rows.
Setting $\varepsilon_f h_f = 1$ on those five rows and $0$ on the remaining three makes $D J$ surjective onto $\C^5$ and $J^t D$ injective on $\C^5$, so $\rank(2 J^t D J) = 5$.
Nonvanishing of a $5 \times 5$ minor gives a nonempty open set of constant weights at $x^*$.
\end{proof}

\begin{remark}
Uniform weights $h_f \equiv 1$ do not achieve rank $5$ at every regular torus point of BKP: at the all-ones solution $\tau_v \equiv 1$, the face gradient in slot order is $(1,-1,1,-1,-1,1,-1,1)$, and the vector $w$ with $w_v = 0$ for $|v| \le 2$, $w_v = 1$ for $|v| = 3$, and $w_{1234} = 2$ satisfies $Jw = (1,\dots,1)^t$ while $J^t \varepsilon = 0$, so $\Hess(S) w = 0$ with $w \notin \ker J$, giving $\rank \Hess(S) \le 4$.
Nevertheless, Proposition~\ref{prop:squares} shows that condition~\textup{(iv)} does not separate nontrivial Lagrangians from constraint squares.
\end{remark}

\section{Cell separation: four-cube corners and three-dimensional planar Euler--Lagrange equations}\label{sec:separation}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  panel/.style={draw=black!65, rounded corners=2.5pt, fill=black!2.5, inner sep=6pt, text width=6.35cm, minimum height=5.15cm}
]
  \node[panel] (L) at (0,0) {};
  \node[font=\footnotesize\bfseries, anchor=north] at (L.north) [yshift=-6pt]
    {(a) Four-cube $\{0,1\}^4$ ($16$-point star)};
  \begin{scope}[shift={(-0.30,-0.02)}, scale=0.88]
    \coordinate (O000) at (-1.55,-1.05);
    \coordinate (O100) at ( 0.45,-1.05);
    \coordinate (O010) at (-0.65,-0.35);
    \coordinate (O110) at ( 1.35,-0.35);
    \coordinate (O001) at (-1.55, 0.75);
    \coordinate (O101) at ( 0.45, 0.75);
    \coordinate (O011) at (-0.65, 1.45);
    \coordinate (O111) at ( 1.35, 1.45);
    \coordinate (I000) at (-0.75,-0.52);
    \coordinate (I100) at ( 0.25,-0.52);
    \coordinate (I010) at (-0.30,-0.17);
    \coordinate (I110) at ( 0.70,-0.17);
    \coordinate (I001) at (-0.75, 0.38);
    \coordinate (I101) at ( 0.25, 0.38);
    \coordinate (I011) at (-0.30, 0.73);
    \coordinate (I111) at ( 0.70, 0.73);
    \foreach \v in {000,100,010,110,001,101,011,111}{
      \draw[black!35, thin] (O\v) -- (I\v);
    }
    \draw[red!70!black, thick, fill=red!6, fill opacity=0.30]
      (O000) -- (O100) -- (O101) -- (O001) -- cycle;
    \draw[red!70!black, thick]
      (O001) -- (O011) -- (O111) -- (O101)
      (O100) -- (O110) -- (O111);
    \draw[red!70!black, semithick, densely dashed]
      (O000) -- (O010) -- (O110) (O010) -- (O011);
    \draw[blue!68!black, thick, fill=blue!8, fill opacity=0.45]
      (I000) -- (I100) -- (I101) -- (I001) -- cycle;
    \draw[blue!68!black, thick]
      (I001) -- (I011) -- (I111) -- (I101)
      (I100) -- (I110) -- (I111);
    \draw[blue!68!black, semithick, densely dashed]
      (I000) -- (I010) -- (I110) (I010) -- (I011);
    \foreach \v in {000,100,010,110,001,101,011,111}{
      \fill[red!70!black] (O\v) circle (1.4pt);
      \fill[blue!68!black] (I\v) circle (1.4pt);
    }
    \node[font=\scriptsize, blue!68!black, anchor=west] at (1.50, 0.15) {$f_-$ ($8$ pts)};
    \node[font=\scriptsize, red!70!black, anchor=west] at (1.50, 1.05) {$f_+$ ($8$ pts)};
    \draw[->, >=Stealth, thin, blue!68!black] (1.48, 0.15) -- (0.76, 0.15);
    \draw[->, >=Stealth, thin, red!70!black] (1.48, 1.05) -- (1.05, 1.15);
  \end{scope}
  \node[font=\scriptsize, align=center, anchor=south] at (L.south) [yshift=7pt]
    {disjoint opposite $3$-faces $f_- \cap f_+ = \varnothing$, yet\\
     $\dim(F_{f_-}\cap F_{f_+}) = 3$ in $T_a^* V \cong \C^{11}$};

  \node[panel] (R) at (7.15,0) {};
  \node[font=\footnotesize\bfseries, anchor=north] at (R.north) [yshift=-6pt]
    {(b) Planar Euler--Lagrange star ($27$ pts)};
  \begin{scope}[shift={(7.15,0.02)}, scale=0.78]
    \foreach \x in {-1,0,1}{
      \foreach \y in {-1,0,1}{
        \draw[black!32, thin]
          ({\x*1.05 + \y*0.56}, {\x*(-0.24) + \y*0.46 - 0.98}) --
          ({\x*1.05 + \y*0.56}, {\x*(-0.24) + \y*0.46 + 0.98});
      }
    }
    \foreach \x in {-1,0,1}{
      \foreach \z in {-1,0,1}{
        \draw[black!32, thin]
          ({\x*1.05 - 0.56}, {\x*(-0.24) - 0.46 + \z*0.98}) --
          ({\x*1.05 + 0.56}, {\x*(-0.24) + 0.46 + \z*0.98});
      }
    }
    \foreach \y in {-1,0,1}{
      \foreach \z in {-1,0,1}{
        \draw[black!32, thin]
          ({-1.05 + \y*0.56}, {0.24 + \y*0.46 + \z*0.98}) --
          ({ 1.05 + \y*0.56}, {-0.24 + \y*0.46 + \z*0.98});
      }
    }
    \draw[teal!65!black, thick, fill=teal!12, fill opacity=0.45]
      (0,0) -- (1.05,-0.24) -- (1.05,0.74) -- (0,0.98) -- cycle;
    \draw[teal!65!black, thick, fill=teal!8, fill opacity=0.35]
      (0,0.98) -- (1.05,0.74) -- (1.61,1.20) -- (0.56,1.44) -- cycle;
    \draw[teal!65!black, thick, fill=teal!16, fill opacity=0.35]
      (1.05,-0.24) -- (1.61,0.22) -- (1.61,1.20) -- (1.05,0.74) -- cycle;
    \foreach \x in {-1,0,1}{
      \foreach \y in {-1,0,1}{
        \foreach \z in {-1,0,1}{
          \fill[black!55] ({\x*1.05 + \y*0.56}, {\x*(-0.24) + \y*0.46 + \z*0.98}) circle (1.3pt);
        }
      }
    }
    \fill[red!75!black] (0,0) circle (2.8pt);
    \node[font=\scriptsize, red!75!black, fill=white, fill opacity=0.88, text opacity=1, inner sep=1pt, anchor=east]
      at (-0.16, -0.05) {$x_{000}$};
    \node[font=\scriptsize, teal!65!black, anchor=west] at (1.72, 0.95) {$8$ cubes};
  \end{scope}
  \node[font=\scriptsize, align=center, anchor=south] at (R.south) [yshift=7pt]
    {variation at $x_{000}$ sums $8$ incident $3$-cubes\\
     on the $19$-dim.\ $3\mathrm{D}$ germ (no $4\mathrm{D}$ closure)};
\end{tikzpicture}
\caption{Geometric contrast between the two ambient variational tests (Sections~\ref{sec:separation} and~\ref{sec:conjh}). (a)~On the four-cube $\{0,1\}^4$, the sixteen corner equations separate onto single $3$-cubes (Lemma~\ref{lem:bkp-sep}), while for closure alone opposite $3$-faces $f_-, f_+$ share no vertex yet overlap in a $3$-dimensional cotangent subspace $U_l = F_{f_-} \cap F_{f_+}$. (b)~On $\Z^3$, varying an autonomous eight-point density at $x_{000}$ couples the eight incident unit cubes on a $27$-point stencil.}
\label{fig:variational-stencils}
\end{figure}

\begin{definition}[Two-face-additive cell space]\label{def:Pv}
On a single three-cube $W = \{R = 0\} \subset \C^8$ near a regular point $a$ (all slopes $\partial_{X_s} R(a) \neq 0$), eliminate $X_{\bar v}$ using $R = 0$ to obtain seven independent local coordinates $\{X_w : w \neq \bar v\}$ on $W$.
Denote by $P_v$ the space of germs of holomorphic functions of these seven coordinates that decompose as sums of three functions supported on the three $2$-faces containing vertex $v$ (for $v = 0$, the three $2$-faces $\{0,1,2,4\}$, $\{0,1,3,5\}$, $\{0,2,3,6\}$).
\end{definition}

\begin{lemma}[Four-cube corner separation (paper proof)]\label{lem:bkp-sep}
Let $V \subset \C^{16}$ be a smooth $11$-dimensional local solution germ near a regular point $x^*$ where all sixteen star charts exist.
If $L = (L_f)$ satisfies the sixteen corner equations on $V$, then on every $3$-face $f$ and at every vertex $v \in f$, the restricted ambient derivative $p_{f,v} := (\partial_{x_v} L_f)|_{W_f}$ lies in $P_v$.
Moreover, in each star chart, the signed sum of the four extended derivatives vanishes identically in the $11$ free star variables.
\end{lemma}
\begin{proof}
At vertex $v = \varnothing$, the star chart eliminates the four distance-$3$ vertices using the four incident lower face equations (each depending only on the seven remaining variables of its own face) and $x_{1234}$ using an upper face equation, leaving the $11$ coordinates of weight $\le 2$ as free holomorphic variables on $V$.
In these coordinates, for face $f = (4,0)$ (non-antipode variables $x_\varnothing, x_1, x_2, x_3, x_{12}, x_{13}, x_{23}$), the seven differential operators
\begin{equation}\label{eq:sr-ops}
  \partial_{12}\partial_{13},\ \partial_{12}\partial_{23},\ \partial_{13}\partial_{23},\
  \partial_{12}\partial_{3},\ \partial_{13}\partial_{2},\ \partial_{23}\partial_{1},\
  \partial_{1}\partial_{2}\partial_{3}
\end{equation}
annihilate all three other incident faces identically, because each subset uses all three directions $\{1,2,3\}$ and lies in no other lower face.
Applying~\eqref{eq:sr-ops} to $\sum_{l=1}^4 \varepsilon_{(l,0)} p_{(l,0),\varnothing} = 0$ and dividing by $\varepsilon_{(4,0)}$ shows that $p_{(4,0),\varnothing}$ is killed by the Stanley--Reisner ideal of the three $2$-faces through $\varnothing$.
Every surviving Taylor monomial lies in at least one of those three $2$-faces; assigning each monomial to its first containing $2$-face splits $p_{(4,0),\varnothing}$ into three convergent $2$-face functions on a polydisc, giving $p_{(4,0),\varnothing} \in P_\varnothing$.
Relabelling the four-cube directions at any other center $v$ gives $p_{f,v} \in P_v$ for all $f$ and $v \in f$.
Because each extended $p_{f,v}$ is independent of its antipode, it uses only the $11$ free coordinates of the star at $v$, so the corner equation holds as an ambient identity in those $11$ variables.
\end{proof}

The exact same seven Stanley--Reisner annihilators arise in a purely three-dimensional setting on $\Z^3$, with no four-cube and no closure relation.

\begin{lemma}[Strictly three-dimensional planar Euler--Lagrange separation (paper proof)]\label{lem:planar-el-sep}
Let $R(X) = 0$ be a multiaffine cube equation and consider the $27$-point stencil $\{-1,0,1\}^3 \subset \Z^3$, covered by the eight elementary cubes $C_{a,b,c} = \{a,a+1\}\times\{b,b+1\}\times\{c,c+1\}$ for $(a,b,c) \in \{-1,0\}^3$, cutting out $V_{\mathrm{3D}} \subset \C^{27}$.
Near any regular $3$D solution $x^* \in V_{\mathrm{3D}}$ (all slopes $\partial_{X_s} R(x^*|_{C_{a,b,c}}) \neq 0$), suppose eight holomorphic densities $L_{a,b,c}$ satisfy the planar $3$D Euler--Lagrange equation at $(0,0,0)$ identically on $V_{\mathrm{3D}}$:
\[
  E_L(x) := \sum_{s \in \{0,1\}^3} \frac{\partial L_{-s}}{\partial X_s}\big(x|_{C_{-s}}\big) = 0.
\]
Then for every $s \in \{0,1\}^3$, the restricted derivative $p_s := (\partial_{X_s} L_{-s})|_{W}$ on cube $C_{-s}$ lies in $P_s$.
\end{lemma}
\begin{proof}
Each of the eight far corners $(\pm 1, \pm 1, \pm 1)$ of $\{-1,0,1\}^3$ belongs to a unique elementary cube $C_{a,b,c}$.
Since all corner slopes are nonzero, the Jacobian of the eight cube equations with respect to the eight corners is diagonal and invertible, so the $19$ non-corner vertices $u$ form free holomorphic coordinates on $V_{\mathrm{3D}}$ near $x^*$, with each eliminated corner depending only on the seven non-corner vertices of its unique cube.

For the positive cube $C_{0,0,0}$ (non-corner slots $0=(0,0,0)$, $1=(1,0,0)$, $2=(0,1,0)$, $3=(0,0,1)$, $4=(1,1,0)$, $5=(1,0,1)$, $6=(0,1,1)$), a subset of these seven sites lies in $C_{0,0,0}$ and in no other cube $C_{a,b,c}$ precisely when the union of its positive coordinate directions is $\{1,2,3\}$.
The minimal such subsets are precisely the seven supports $\{4,5\}, \{4,6\}, \{5,6\}, \{4,3\}, \{5,2\}, \{6,1\}, \{1,2,3\}$ of~\eqref{eq:sr-ops}.
Applying the corresponding seven partial derivative operators to $E_L(x(u)) = 0$ annihilates all seven other cubes identically, forcing $p_0 \in P_0$ on a polydisc.
Reflecting the site coordinates by $(-1)^{s_i}$ yields $p_s \in P_s$ on $C_{-s}$ for every $s \in \{0,1\}^3$.
\end{proof}

\section{Universal symbol lemma and first-order cell obstruction}\label{sec:cell}

\begin{definition}[Cell problem and symbol spaces]\label{def:cell-problem}
On a single regular three-cube $W = \{R = 0\} \subset \C^8$ near $a$ with slopes $n_v = \partial_v R(a) \neq 0$, the \emph{cell problem} asks for $p = (p_v)$ with $p_v \in P_v$ such that $\omega = \sum_v p_v\,dX_v$ satisfies $\iota_W^*(d\omega) = 0$.
On the six-point octahedron $W = \{R = 0\} \subset \C^6$ (slots $1,\dots,6$ with antipodal pairs $(1,6),(2,5),(3,4)$), we use the \emph{six-triangle stencil} obtained by deleting slots $0$ and $7$ from the six cube squares: $\{1,2,4\}$, $\{1,3,5\}$, $\{2,3,6\}$, $\{1,4,5\}$, $\{2,4,6\}$, $\{3,5,6\}$, and define $P_v$ analogously as sums of functions of the three triangles containing $v$ (independent of its antipode).
Trivial cell solutions are ambient gradients $p_v = \partial_v M$ of $2$-face (resp.\ six-triangle) sums $M$.
The degree-$d$ \emph{symbol space} at normal $n$ is
\[
  G_d(n) := \Big\{p = (p_v) : p_v \in P_v^{(d)},\ \iota_{H_n}^* d\!\Big(\sum_v p_v\,dt_v\Big) = 0\Big\},
  \qquad H_n := \Big\{\sum_v n_v t_v = 0\Big\},
\]
with trivial subspace $T_d \subset G_d(n)$ of gradients of degree-$(d+1)$ $2$-face (resp.\ six-triangle) sums.
\end{definition}

\begin{lemma}[Universal symbol lemma (paper proof)]\label{lem:universal-symbol}
At any regular point $a \in W$ (all slopes $n_v \neq 0$), the diagonal scaling $s = D_n t$ ($s_v = n_v t_v$, with covector scaling $p_v \mapsto n_v^{-1} p_v \circ D_n^{-1}$) identifies $G_d(n)$ with $G_d(1,\dots,1)$, preserving $T_d$.
Consequently, at every regular point of every multiaffine cube equation (resp.\ six-triangle octahedron equation), $\dim G_d = \dim T_d$ for all $d \ge 2$, while $\dim(G_1/T_1) = e$ with $e = 3$ (cube) or $e = 2$ (octahedron).
\end{lemma}
\begin{proof}
The scaling $D_n$ preserves coordinate faces and maps $H_n$ onto $H_1$.
For $d = 2$ at $n = (1,\dots,1)$, using tangent basis vectors $T_i = e_i - e_0$ and taking the coefficient of tangent coordinate $k$ in $d\omega(T_i, T_j)$ yields one fixed integer matrix for each cell type: $147 \times 176$ of rank $96$ ($\dim G_2 = 80 = 8 + 2\cdot 24 + 6\cdot 4 = \dim T_2$) for the three-cube, and $50 \times 72$ of rank $36$ ($\dim G_2 = 36 = 6 + 2\cdot 12 + 6 = \dim T_2$) for the octahedron (where Euler's identity shows that the gradients of allowed cubic monomials are independent; rational rank persists over $\C$).

For $d \ge 3$, differentiating $\omega$ along any tangent vector $u \in H_1$ preserves $P_v$ and lowers degree by $1$, so by induction every tangent derivative of the ambient $2$-form $\Omega = d\omega$ vanishes.
By homogeneity, $\Omega = \lambda^{d-1}\Omega_0$ where $\lambda = \sum_v t_v$ and $\Omega_0$ is a constant $2$-form.
Because $p_v$ is independent of $t_{\bar v}$, $\partial_{\bar v}\partial_{\bar w}\Omega_{vw} = 0$, which gives $(d-1)(d-2)\lambda^{d-3}(\Omega_0)_{vw} = 0$; since $d \ge 3$, $\Omega_0 = 0$.
Thus $d\omega = 0$ identically in ambient variables, and Euler's homotopy $M = (\sum_v t_v p_v)/(d+1)$ preserves face support and satisfies $dM = \omega$, proving $G_d = T_d$.

For $d = 1$, a constant $2$-form $\Omega$ vanishing on $H_1 = \ker ds$ ($s = \sum_v t_v$) has the form $\Omega = ds \wedge d\gamma$ for a linear form $\gamma = \sum_v \rho_v t_v$ (unique modulo $s$).
Antipode independence $\Omega_{v\bar v} = 0$ forces $\rho_v = \rho_{\bar v} =: \rho_{P(v)}$ on every antipodal pair $P$, leaving $e = 4 - 1 = 3$ (cube) or $e = 3 - 1 = 2$ (octahedron) parameters.
Each parameter is realized by the supported linear $1$-form $\omega_1 = \frac{1}{2}(s\,d\gamma - \gamma\,ds)$, with $D_{vw} = \frac{1}{2}(\rho_{P(v)} - \rho_{P(w)})$, and any residual symmetric matrix with zero antipodal entries integrates to a supported quadratic potential.
\end{proof}

\begin{proposition}[Universal first-order obstruction (paper proof)]\label{prop:universal-ob}
In scaled centered coordinates $t_v = n_v(X_v - a_v)$, write $F(t) = \sum_v t_v + \frac{1}{2} t^T H t + O(t^3)$ with $H_{vw} = \partial_v\partial_w R(a)/(n_v n_w)$ ($H_{vv} = 0$), $s = \sum_v t_v$, and $h = \frac{1}{2} t^T H t$.
A first-order class represented by $\omega_1 = \frac{1}{2}(s\,d\gamma - \gamma\,ds)$ extends through second order if and only if there exists a supported quadratic $1$-form $\omega_2$ such that
\begin{equation}\label{eq:ob-2}
  d\omega_2|_{\ker ds} = (dh \wedge d\gamma)|_{\ker ds}.
\end{equation}
In bases for $G_2$ and $G_1/T_1$, \eqref{eq:ob-2} has the form $A_2 z = -A_{1\to 2}(H) X_{\mathrm{exc}} x$, solvable if and only if $\Ob(H) x := Y^T A_{1\to 2}(H) X_{\mathrm{exc}} x = 0$, where $Y$ spans $\ker A_2^T$ ($\dim Y = 51$ for the cube, $14$ for the octahedron).
Thus the space of first-order classes modulo trivial jets extending through second order has dimension $E(2,1) = e - \rank \Ob(H)$, and the map from holomorphic cell solutions modulo ambient gradients to $\ker\Ob(H)$ is injective.
\end{proposition}
\begin{proof}
Substituting $ds = -dh + O(t^2)$ on $W = \{F = 0\}$ into $d(\omega_1 + \omega_2) = ds \wedge d\gamma + d\omega_2$ gives~\eqref{eq:ob-2} at leading order.
If two holomorphic cell solutions agree modulo trivial gradients through first order, subtracting those gradients and successively removing higher leading homogeneous terms via Lemma~\ref{lem:universal-symbol} shows their extended difference has formally vanishing ambient curl; since it is holomorphic, its curl vanishes identically, and radial integration with support splitting gives a convergent supported potential.
\end{proof}

\begin{theorem}[Miwa rank-$3$ rigidity and octahedron dichotomy (paper proof)]\label{thm:miwa-oct}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Miwa cells:} For $R = \sum_P c_P X_v X_{\bar v} - c$ ($c_P \neq 0$, any $c \in \C$) and any point $a \in W \cap (\C^*)^8$, set $\kappa_P = (c_P a_v a_{\bar v})^{-1} \in \C^*$. Then $\rank \Ob(H) = 3$, so every holomorphic cell solution is trivial at every point of $W \cap (\C^*)^8$.
  \item \emph{Octahedron cells:} For $R = c_0 X_0 X_5 + c_1 X_1 X_4 + c_2 X_2 X_3 - c$ ($c_i \neq 0$, slots shifted to $0,\dots,5$) at any $a \in W \cap (\C^*)^6$, set $\kappa_i = (c_i a_i a_{5-i})^{-1}$. Then every surviving first-order pair vector $(\rho_0,\rho_1,\rho_2)$ satisfies
  \[
    \begin{pmatrix} -\kappa_1 & -\kappa_2 \\ -\kappa_0 & \kappa_0 + \kappa_2 \end{pmatrix}
    \begin{pmatrix} \rho_0 - \rho_2 \\ \rho_0 - \rho_1 \end{pmatrix} = 0,
    \qquad
    \det = -(\kappa_0\kappa_1 + \kappa_0\kappa_2 + \kappa_1\kappa_2) = -c\,\kappa_0\kappa_1\kappa_2.
  \]
  Consequently, the six-triangle cell problem has a one-dimensional quotient (realized by the dilogarithm $3$-form of~\cite{LNQ09}) at every point of $W \cap (\C^*)^6$ if and only if $c = 0$, and only trivial solutions if $c \neq 0$.
\end{enumerate}
\end{theorem}
\begin{proof}
Let $u, v, w \in \ker ds$ be three tangent differences such that no allowed $2$-face (resp.\ triangle) meets all three supports.
Differentiating~\eqref{eq:ob-2} along $u$ and evaluating on $(v, w)$ kills every supported summand of $d\omega_2$, leaving $H(u,v)\gamma(w) - H(u,w)\gamma(v) = 0$; cycling $(u,v,w)$ yields the necessary obstruction
\begin{equation}\label{eq:triple-test}
  H(u,v)\gamma(w) = H(u,w)\gamma(v) = H(v,w)\gamma(u).
\end{equation}
For~\textup{(i)}, for the three antipodal pairs $A = 07, B = 16, C = 25$, take $u = e_0 - e_1$, $v = e_7 - e_5$, $w = e_2 - e_6$.
In each coordinate direction, two of the supports are fixed on opposite sides, so no $2$-face meets all three.
The mixed Hessian entries are $\kappa_A, \kappa_B, -\kappa_C$, so~\eqref{eq:triple-test} gives
\[
  \kappa_A(\rho_C - \rho_B) = \kappa_B(\rho_A - \rho_C) = \kappa_C(\rho_B - \rho_A).
\]
By cube relabelling, the same relation holds for every triple of the four antipodal pairs.
If any two $\rho_P$ agree, all four agree (trivial).
Otherwise, summing the three differences forces $\kappa_A^{-1} + \kappa_B^{-1} + \kappa_C^{-1} = 0$ for every triple, hence all four $\kappa_P$ are equal and $3\kappa_A^{-1} = 0$, impossible in characteristic $0$.

For~\textup{(ii)}, flipping the third coordinate bit gives $u = e_3 - e_5$, $v = e_4 - e_1$, $w = e_6 - e_2$ in slots $1,\dots,6$ (using pairs $16, 25, 34$, relabelled $0, 1, 2$).
Equation~\eqref{eq:triple-test} yields the displayed $2\times 2$ linear system with determinant $-c\,\kappa_0\kappa_1\kappa_2$.
Since $\kappa_1 \neq 0$, its rank is $2$ when $c \neq 0$ (no nontrivial classes) and $1$ when $c = 0$ (at most a one-dimensional quotient).
When $c = 0$, rescaling one endpoint of each pair transforms $R$ to $X_1 X_6 - X_2 X_5 + X_3 X_4$, where the dilogarithm block in Theorem~\ref{thm:kp-4cube} has nonzero ambient curl and realizes the unique cell class everywhere on the torus.
\end{proof}

\section{Main rigidity and uniqueness theorems for BKP and KP}\label{sec:bkp-kp}

\begin{theorem}[BKP/Miwa eight-point corner rigidity (paper proof)]\label{thm:bkp-nogo}
Let $V^\circ \subset \C^{16}$ be the smooth $11$-dimensional main chart of the four-cube BKP variety (or any consistent system whose eight faces carry Miwa-type quadrics $\sum_P c_P X_v X_{\bar v} = c$ with $c_P \neq 0$, possibly face-dependent, at a torus point $x^* \in V^\circ \cap (\C^*)^{16}$ where all sixteen star charts exist).
Then every holomorphic eight-point $3$-form $L = (L_f)$ satisfying the sixteen corner equations on $V^\circ$ near $x^*$ has the trivial form
\[
  L_f = (d_h m)_f + b_f + R_f, \qquad R_f \in (Q_f)^2,
\]
with $m$ a holomorphic $2$-cochain of $2$-face functions and $b_f \in \C$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:bkp-sep}, each face satisfies $p_{f,v} \in P_v$, and $\iota_{W_f}^*(\sum_v p_{f,v}\,dX_v) = d(L_f|_{W_f})$ is closed on $W_f$.
By Proposition~\ref{prop:universal-ob} and Theorem~\ref{thm:miwa-oct}\textup{(i)}, $p_{f,v} = \partial_v M_f$ for a holomorphic $2$-face sum $M_f$ on a polydisc.
Setting $c_f := (L_f - M_f)(x^*|_f)$, the difference $L_f - M_f - c_f$ vanishes on the connected hypersurface germ $W_f$ and has all ambient first derivatives zero along $W_f$; in local transverse coordinates $(Q_f, t')$, Taylor division gives $L_f - M_f - c_f = g_f Q_f^2$ holomorphically.
By Lemma~\ref{lem:bkp-sep}, at every vertex $v$ the signed sum of $\partial_v M_f$ vanishes identically in the $11$ free star variables, so the ambient sum $\sum_f \varepsilon_f M_f$ has zero gradient and is constant.
Proposition~\ref{prop:stencil} then gives $M = d_h m + \mathrm{const}$.
\end{proof}

\begin{theorem}[Strictly three-dimensional planar Euler--Lagrange rigidity (paper proof)]\label{thm:planar-el-3d}
Let $R(X) = 0$ be any Miwa-type cube quadric (in particular discrete BKP) admitting a constant regular solution $x^* \equiv b \in \C^*$ ($b^2 \sum_P c_P = c$).
Let $L(X_0,\dots,X_7)$ be a holomorphic autonomous eight-point density near $(b,\dots,b)$ whose $27$-point planar $3$D Euler--Lagrange equation $E_L(x) = \sum_{s \in \{0,1\}^3} (\partial_{X_s} L)(x|_{C_{-s}}) = 0$ vanishes identically on the local $19$-dimensional $3$D solution germ $V_{\mathrm{3D}} \subset \C^{27}$.
Then near $(b,\dots,b)$,
\[
  L = \Delta_1 A + \Delta_2 B + \Delta_3 C + \mathrm{const} + g \cdot R^2
\]
for holomorphic $2$-face functions $A, B, C$ (where $\Delta_k = T_k - 1$) and holomorphic $g$.
\end{theorem}
\begin{proof}
At the constant solution $x^* \equiv b$, all eight cubes share the same ordered base tuple $(b,\dots,b)$, so Lemma~\ref{lem:planar-el-sep} gives $p_s = (\partial_{X_s} L)|_W \in P_s$ for all eight vertices $s \in \{0,1\}^3$ of the single density $L$.
By Proposition~\ref{prop:universal-ob}, Theorem~\ref{thm:miwa-oct}\textup{(i)}, and transverse Taylor division, $L = M + \mathrm{const} + g R^2$ for a holomorphic $2$-face sum $M$ and holomorphic $g$.
Since the derivative of $g R^2$ vanishes on $V_{\mathrm{3D}}$ and every $2$-face through $(0,0,0)$ consists solely of non-corner vertices, $E_M = 0$ holds identically off-shell in the $19$ free coordinates.

Expand $M$ in deviations from $b$ and group nonconstant monomials by translation of their exponent pattern inside $\{0,1\}^3$.
For each orbit with base pattern $\mu$ (shifted to touch all three lower $2$-faces) and translates $T^a \mu$ having coefficients $b_a$, any vertex $v$ with exponent $m_v > 0$ in $\mu$ produces the monomial $T^{-v}(\partial_v \mu)/m_v$ in $E_M$ with coefficient $m_v \sum_a b_a$ (since a finite nonempty support has no nonzero translation stabilizer, no other orbit contributes).
Thus $\sum_a b_a = 0$ in every orbit.
Writing $\sum_a b_a T^a \mu = \sum_a b_a (T^a \mu - \mu)$ and telescoping each difference along at most three coordinate steps of zero pattern width puts every lower term on the corresponding lower $2$-face, preserving the absolute monomial norm on a smaller equal-radius polydisc and giving convergent $2$-face functions $A, B, C$ with $M - M(b,\dots,b) = \Delta_1 A + \Delta_2 B + \Delta_3 C$.
\end{proof}

\begin{theorem}[Four-cube KP uniqueness (paper proof)]\label{thm:kp-4cube}
Let $V_{\mathrm{KP}} \subset \C^{14}$ be the $9$-dimensional four-cube homogeneous Hirota--Miwa variety on the $14$ active vertices of weights $1,2,3$, with face equations $Q_f = X_1 X_6 - X_2 X_5 + X_3 X_4 = 0$ on active face slots $(i,j,k,ij,ik,jk)$ (plus the fixed direction on upper faces).
Near every torus point $x^* \in V_{\mathrm{KP}} \cap (\C^*)^{14}$, every holomorphic eight-face six-point $3$-form $L = (L_f)$ satisfying the $14$ active ambient corner equations on $V_{\mathrm{KP}}$ has the form
\[
  L_f = \lambda\, L^0_f + (d_h m)_f + b_f + R_f, \qquad R_f \in (Q_f)^2,
\]
with a unique global constant $\lambda \in \C$, constants $b_f \in \C$, and a holomorphic $2$-cochain $m$ supported on jointly active $2$-face variables, where $L^0_f$ is the ordered dilogarithm block of~\cite[(2.5)]{LNQ09}:
\[
  L^0 = (u_k + u_{ij} - u_j - u_{ik})(u_j - u_i)
        - \operatorname{Li}_2\!\big(\exp(u_k + u_{ij} - u_j - u_{ik})\big),
  \qquad u_v = \log x_v,
\]
using a common local logarithm $u_v$ for each global active variable and the local dilogarithm branch with derivative $-\log(1-z)/z$ matching $\log(1-z) = u_i + u_{jk} - u_j - u_{ik}$ on shell.
\end{theorem}
\begin{proof}
\textbf{Step 1 (Star charts and separation).}
At the weight-$2$ vertex $x_{12}$, the nine vertices $\{x_1, x_2, x_{12}, x_{13}, x_{14}, x_{23}, x_{24}, x_{123}, x_{124}\}$ form a local chart on $V_{\mathrm{KP}} \cap (\C^*)^{14}$: the four incident equations solve for
\[
  (x_3, x_4, x_{134}, x_{234})
  = \frac{1}{x_{12}}\big(x_2 x_{13} - x_1 x_{23},\ x_2 x_{14} - x_1 x_{24},\
                         x_{13} x_{124} - x_{14} x_{123},\ x_{23} x_{124} - x_{24} x_{123}\big),
\]
a fifth equation $x_1 x_{34} = x_3 x_{14} - x_4 x_{13}$ gives $x_{34} = (x_{13}x_{24} - x_{14}x_{23})/x_{12}$ after canceling $x_1$ on the torus, and direct substitution verifies the remaining three equations identically.
Eliminating the four antipodes of $x_{12}$ leaves the four incident faces supported (besides $x_{12}$) on the variable sets:
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Face $(1,1)$ & Face $(2,1)$ & Face $(3,0)$ & Face $(4,0)$ \\
\midrule
$\{13, 14, 123, 124\}$ & $\{23, 24, 123, 124\}$ & $\{1, 2, 14, 24\}$ & $\{1, 2, 13, 23\}$ \\
\bottomrule
\end{tabular}
\end{center}
Applying the five mixed partial derivative operators
\[
  \partial_{13}\partial_{14},\quad \partial_{13}\partial_{124},\quad
  \partial_{14}\partial_{123},\quad \partial_{13}\partial_{123},\quad
  \partial_{14}\partial_{124}
\]
to the corner equation at $x_{12}$ annihilates the other three faces and forces
\[
  p_{(1,1),x_{12}} = A(x_{12}, x_{123}, x_{124}) + B(x_{12}, x_{13}) + C(x_{12}, x_{14}),
\]
where each two-site term lies in a containing triangle of the six-triangle stencil.
The analogous pairs give the same triangle-additive conclusion for the other three incident faces (paired group $\{123,124\}$ on upper faces, $\{1,2\}$ on lower faces).
At the weight-$1$ vertex $x_1$ (and by global complementation at weight-$3$), solving $x_{ab} = (x_a x_{1b} - x_b x_{1a})/x_1$ ($2 \le a < b \le 4$) and the two upper equations with $x_{12}$ gives a smooth $9$-variable chart; the four mixed partials $\partial_3\partial_4, \partial_3\partial_{14}, \partial_{13}\partial_4, \partial_{13}\partial_{14}$ force $p_{(2,0),x_1} = A(x_1,x_3,x_{13}) + B(x_1,x_4,x_{14})$ (and symmetrically on $(3,0), (4,0)$).
Triangular minors give the analogous charts at all $14$ active centers.

\textbf{Step 2 (Cell uniqueness and curl gluing).}
On each face $f$, differentiating $L^0_f$ before restriction in local log coordinates $(a,b,c,d,e,h) = (u_i,u_j,u_k,u_{ij},u_{ik},u_{jk})$ gives $d(L^0_f)|_{W_f} = r\,d(b-a) + (h-e)\,dr$ ($r = c+d-b-e$), whose extended log-gradient is
\[
  q^0 = (b - c - d + e,\ c + d - b - h,\ h - e,\ h - e,\ e - h,\ 0),
\]
with nonzero curl $\partial_c q^0_a - \partial_a q^0_c = -1$.
By Theorem~\ref{thm:miwa-oct}\textup{(ii)}, $q_f := (x_v p_{f,v}) = \lambda_f q_f^0 + \nabla_u M_f$ for unique scalars $\lambda_f \in \C$ and six-triangle sums $M_f$.
The signed sum of the eight embedded $6\times 6$ coefficient matrices of $q^0$ (padded by zeros in inactive slots) vanishes identically on the four-cube, so $\lambda_0 = \dots = \lambda_7 = 1$ solves all $14$ corner equations.
Because each restricted derivative excludes its antipode, the extended signed log-corner equations hold as ambient identities in the free star variables; taking the antisymmetric log-derivative $\partial_{u_w}(\text{corner}_v) - \partial_{u_v}(\text{corner}_w)$ eliminates every symmetric Hessian $\Hess(M_f)$ identically and yields at the seven decimal bitmask pairs $(2,4), (2,8), (4,8), (6,10), (6,12), (10,12), (3,5)$ the equations
\begin{align*}
  -\lambda_0+\lambda_6 &= 0, & \lambda_0-\lambda_4 &= 0, & -\lambda_0+\lambda_2 &= 0, &
  \lambda_0-\lambda_3 &= 0, \\
  -\lambda_0+\lambda_5 &= 0, & \lambda_0-\lambda_7 &= 0, & \lambda_1-\lambda_6 &= 0,
\end{align*}
forcing $\lambda_0 = \lambda_1 = \dots = \lambda_7 =: \lambda$.
Subtracting $\lambda L^0$ leaves $L_f - \lambda L^0_f - M_f - b_f \in (Q_f)^2$ by transverse division and $\sum_f \varepsilon_f M_f \equiv \mathrm{const}$ off-shell.
Pairing each nonconstant monomial's signed coefficients with one fixed eligible face (any two eligible faces intersect in a $2$-face containing the support) gives a convergent $2$-face primitive $m$ supported solely on jointly active variables.
\end{proof}

\section{Closure-only rigidity for lattice BKP}\label{sec:conjh}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  stage/.style={draw=black!65, rounded corners=2.5pt, fill=black!3, align=center, inner xsep=6pt, inner ysep=5pt, minimum height=0.95cm, text width=3.20cm},
  pivot/.style={draw=teal!65!black, thick, rounded corners=3pt, fill=teal!8, align=center, inner xsep=10pt, inner ysep=5pt, minimum height=0.82cm},
  arr/.style={->, >=Stealth, thick, black!75}
]
  \node[stage] (a1) at (0, 2.70) {$\sum_f \varepsilon_f \ell_f(\pi_f) \equiv C$\\[-1pt]{\scriptsize\color{black!65}(on-shell closure alone)}};
  \node[stage] (a2) at (5.35, 2.70) {$\dim M_d = 4\binom{d+2}{2}-24$\\[-1pt]{\scriptsize\color{black!65}($d \ge 4$: symbol cohom.\ $\neq 0$)}};
  \node[stage] (a3) at (10.70, 2.70) {$I_{\mathrm{obs}} = \bigcap_f I_f \subset R$\\[-1pt]{\scriptsize\color{black!65}(apolar dual $\phi: M^\vee \to O^\vee$)}};

  \node[pivot] (mid) at (5.35, 1.35) {\textbf{Tor-independence:}\quad $I_{\mathrm{obs}} \subset J_l^2 \implies \phi \circ \delta_1^\vee$ strictly $R$-linear};

  \node[stage] (b1) at (0, 0) {$\phi \circ \delta_1^\vee$ onto $\im\phi$\\[-1pt]{\scriptsize\color{black!65}(all degrees $d \ge 4$)}};
  \node[stage] (b2) at (5.35, 0) {$E_{\mathrm{cl}}(5,4) = 0$\\[-1pt]{\scriptsize\color{black!65}(two char-$0$ rank checks)}};
  \node[stage] (b3) at (10.70, 0) {$\ell_f = b_f + (d_h m)_f|_{W_f}$\\[-1pt]{\scriptsize\color{black!65}(holomorphic on $U_{\mathrm{cl}}$)}};

  \draw[arr] (a1) -- node[above=2pt, font=\scriptsize] {$\dim U_l = 3$} (a2);
  \draw[arr] (a2) -- node[above=2pt, font=\scriptsize] {Def.~\ref{def:dual-web}} (a3);
  \draw[arr] (b1) -- node[above=2pt, font=\scriptsize] {Step~2} (b2);
  \draw[arr] (b2) -- node[above=2pt, font=\scriptsize] {Steps~3--5} (b3);

  \draw[arr] (a3.south) |- (mid.east) node[pos=0.26, right=3pt, font=\scriptsize] {Step~1};
  \draw[arr] (mid.west) -| (b1.north) node[pos=0.74, left=3pt, font=\scriptsize] {deg.\ $4$ gen.};
\end{tikzpicture}
\caption{Architecture of the closure-only rigidity proof (Theorem~\ref{thm:conjh}): because opposite $3$-faces produce a persistent symbol cohomology $M_d \neq 0$, the proof passes to the graded dual module over $R = \Sym(T_a V)$, where Tor-independence makes the projected first prolongation strictly $R$-linear and reduces all higher orders to two finite-degree rank bounds and a first-order holomorphic system.}
\label{fig:closure-architecture}
\end{figure}

We now drop all Euler--Lagrange equations and assume only on-shell closure on $V^\circ_{\mathrm{BKP}}$.
Note that if one face takes the constant value $1$ and the other seven take $0$, the signed sum is $\pm 1$ while $(d_h m)_f$ has signed sum $0$; thus exactness for constant closure $C$ holds modulo constants $(b_f)$ with $\sum_f \varepsilon_f b_f = C$ (and literally when $C = 0$, since a closed constant cochain is a cellular coboundary).

\begin{definition}[Eight-web symbol complex, dual module, and obstruction ideal]\label{def:dual-web}
At a regular point $a \in V^\circ_{\mathrm{BKP}}$, set $S = \Sym(T_a^* V)$ and $R = \Sym(T_a V)$, paired degreewise by apolarity $\langle y^\alpha, z^\beta \rangle = \alpha!\,\delta_{\alpha\beta}$.
For each $3$-face $f$, let $F_f = \pi_f^* T^* W_f \subset T_a^* V$ ($\dim F_f = 7$) and $I_f = (F_f^\perp) \subset R$ ($4$ linear forms); for each $2$-face $\sigma = f \cap g$, let $F_\sigma \subset T_a^* V$ be the span of its four coordinate covectors ($\dim F_\sigma = 4$, and $F_f \cap F_g = F_\sigma$ in a common star chart, so $I_\sigma = I_f + I_g$ has $7$ independent linear generators); and for each opposite pair $l \in \{1,2,3,4\}$ ($f_- = 2(l-1)$, $f_+ = f_- + 1$), $F_{f_-} + F_{f_+} = T_a^* V$ gives $\dim(F_{f_-} \cap F_{f_+}) = 3$, so $J_l := I_{f_-} + I_{f_+}$ has $8$ independent linear generators.
In each degree $d \ge 0$, the primal symbol complex is
\begin{align*}
  &\bigoplus_{\sigma} \Sym^d F_\sigma
  \xrightarrow{\ \partial^{\mathrm{sym}}_d\ } \bigoplus_{f=0}^7 \Sym^d F_f
  \xrightarrow{\ s_d\ } \Sym^d T_a^* V, \\
  &B_d := \im \partial^{\mathrm{sym}}_d,\qquad Z_d := \ker s_d,\qquad M_d := Z_d / B_d.
\end{align*}
Define the \emph{obstruction ideal} $I_{\mathrm{obs}} := \bigcap_{f=0}^7 I_f \subset R$, the \emph{opposite-face module} $O^\vee := \bigoplus_{l=1}^4 R/J_l$, and the \emph{dual symbol module}
\[
  M^\vee := H^1\!\Big(R \xrightarrow{\ \alpha\ } \bigoplus_{f=0}^7 R/I_f
                        \xrightarrow{\ \beta\ } \bigoplus_{\sigma} R/I_\sigma\Big)
          = K/T,
\]
where $\alpha(D)_f = \varepsilon_f D \bmod I_f$, $\beta(q)_\sigma = \sum_{f \supset \sigma} e_{f\sigma} q_f \bmod I_\sigma$, $K \subset R^8$ is the preimage of $\ker\beta$, and $T = R\varepsilon + \bigoplus_f I_f e_f$ (so $Z^\vee = R^8/T$ and $B^\vee = R^8/K$).
Placing the same polynomial in $\Sym^d(F_{f_-}\cap F_{f_+})$ on both opposite faces (using $\varepsilon_{f_+} = -\varepsilon_{f_-}$) gives $O_d \hookrightarrow Z_d \to M_d$, whose degreewise dual is $\phi : M^\vee \to O^\vee$, $(q_f) \mapsto (q_{f_-} + q_{f_+} \bmod J_l)_{l=1}^4$.
\end{definition}

\begin{theorem}[Local analytic closure-only rigidity \textup{(paper proof, computation)}]\label{thm:conjh}
There exists a nonempty Zariski-open neighbourhood $U_{\mathrm{cl}} \subset V^\circ_{\mathrm{BKP}}$ containing the rational point $a^*$ with star coordinates $(1,2,3,5,7,11,13,17,19,23,29)$ in increasing decimal mask order ($0,1,2,3,4,5,6,8,9,10,12$) and dependent values $(28,74,112,147,139)$ at masks $7,11,13,14,15$, such that near every $a \in U_{\mathrm{cl}}$, every holomorphic eight-point $3$-form $\ell = (\ell_f)_{f=0}^7$ on $(W_f, a_f)$ satisfying on-shell closure
\[
  \sum_{f=0}^7 \varepsilon_f \ell_f(\pi_f(z)) \equiv C \in \C
\]
is locally exact modulo constants: there exist constants $b_f \in \C$ with $\sum_{f=0}^7 \varepsilon_f b_f = C$ and a holomorphic $2$-face cochain $m = (m_\sigma)$ such that $\ell_f = b_f + (d_h m)_f|_{W_f}$ for all $f = 0,\dots,7$.
When $C = 0$, $\ell = (d_h m)|_W$ literally, so $H^3((A^\bullet/I^\bullet)_a) = 0$ at every germ $a \in U_{\mathrm{cl}}$.
\end{theorem}

\begin{proof}
We divide the proof into five steps, using the centered seven-coordinate chart (omitting local top) on each face.

\textbf{Step 1 (Tor-independence and strict $R$-linearity of $\phi \circ \delta_1^\vee$).}
Expand the centered face chart as $\pi_f(z) = L_f(z) + q_f(z) + O(z^3)$.
For a symbol cocycle $h \in Z_d$, the degree-$(d+1)$ closure obstruction is the image of $\sum_f \varepsilon_f \sum_i (\partial_i h_f)(L_f)\,q_{f,i}$ in $\mathrm{Obs}_{d+1} := \Sym^{d+1}(T_a^* V) / \sum_h \Sym^{d+1}(F_h)$.
Realizing any $h \in B_d$ by a homogeneous $2$-face cochain and taking its actual nonlinear coboundary shows that $B_d$ maps to zero, so this descends to $\delta_1 : M_d \to \mathrm{Obs}_{d+1}$.
On an opposite pair $l$, let $u_{l,1}, u_{l,2}, u_{l,3}$ be a basis of $U_l = F_{f_-} \cap F_{f_+}$ with $u_{l,k} = c_{-,k}^T L_{f_-} = c_{+,k}^T L_{f_+}$, dual lifts $w_{l,k} \in T_a V$ ($u_{l,i}(w_{l,k}) = \delta_{ik}$), and $\Delta_{l,k}(z) := c_{-,k}^T q_{f_-}(z) - c_{+,k}^T q_{f_+}(z) \in \Sym^2(T_a^* V)$.
By apolarity, $\mathrm{Obs}_{d+1}^\vee = (I_{\mathrm{obs}})_{d+1}$ and the projected transpose is
\[
  (\phi \circ \delta_1^\vee)(H)_l
  = \varepsilon_{f_-} \sum_{k=1}^3 w_{l,k}(y)\,\big(\Delta_{l,k}(\partial_y) H\big) \pmod{J_l},
  \qquad H \in (I_{\mathrm{obs}})_{d+1}.
\]
Extending the $8$ independent linear generators of $J_l = I_{f_-} + I_{f_+}$ to coordinates on $T_a V$, a monomial in $I_{f_-} \cap I_{f_+}$ is divisible by a variable from each set, so $I_{f_-} \cap I_{f_+} = I_{f_-} \cdot I_{f_+} \subset J_l^2$, and hence $I_{\mathrm{obs}} \subset J_l^2$ for all $l = 1,\dots,4$.
For any $H \in I_{\mathrm{obs}}$ and $g \in R$, both $H$ and every $\partial_{y_i} H$ vanish modulo $J_l$, so by Leibniz's rule $\Delta_{l,k}(\partial_y)(g H) \equiv g\,\Delta_{l,k}(\partial_y) H \pmod{J_l}$.
Thus the projected transpose $\phi \circ \delta_1^\vee : I_{\mathrm{obs}} \to O^\vee$ is strictly $R$-linear of degree $-1$.

\textbf{Step 2 (Exact-$\Q$ module structure and degree-$4$ surjectivity at $a^*$, computation).}
Over $\Q$ at $a^*$, let $N \subset R^8$ be the preimage in $K$ of $\ker\phi$, and let $P, D \subset R^4$ be the preimages of $\im\phi$ and $\im(\phi \circ \delta_1^\vee)$ (both containing $J = \bigoplus_l J_l e_l$).
Standard-basis Hilbert-series computations in the ordinary homogeneous grading yield the ambient quotients:
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Ambient quotient & Denominator & Numerator coefficients (from degree $0$) \\
\midrule
$R^8/T$ & $(1-t)^4$ & $7, 17, 20, -4, -37, 29, -10, 2$ \\
$R^8/N$ & $(1-t)^4$ & $7, 17, 20, -6, -29, 17, -2$ \\
$R^8/K$ & $(1-t)^4$ & $7, 17, 20, -22, -1, 5, -2$ \\
$R^4/P$ & $1-t$     & $4, 8, 12$ \\
$R^4/D$ & $1-t$     & $4, 8, 12, 5, -5$ \\
\bottomrule
\end{tabular}
\end{center}
with $D \subset P$.
Subtracting numerators gives $H_{\ker\phi}(t) = 2t^3$ and $H_{P/D}(t) = 5t^3$, together with $\dim_{\Q} Z_5 = [t^5] H_{R^8/T}(t) = 1228$, $\dim_{\Q}(R/I_{\mathrm{obs}})_5 = 8\binom{11}{5} - 1228 = 2468$, and $\dim_{\Q}(I_{\mathrm{obs}})_5 = \binom{15}{5} - 2468 = 535$.
Independently, $P$ is minimally generated by the $32$ linear generators of $J$ and $16$ cubics $g_1,\dots,g_{16}$, and all $11 \times 16 = 176$ degree-$4$ products $y_i g_k$ reduce to zero modulo $\mathrm{std}(D)$ over $\Q$.
Hence $D_d = P_d$ and $(D/J)_d = (P/J)_d = \im\phi_d \cong M_d^\vee$ for all $d \ge 4$ (since $\ker\phi_d = 0$ for $d \ge 4$), proving $\delta_1 : M_d \to \mathrm{Obs}_{d+1}$ is injective for all $d \ge 4$ at $a^*$.

\textbf{Step 3 (Exact-$\Q$ fifth-order jet rank bounds at $a^*$, computation).}
Let $A_{\mathrm{all}}$ be the $4367 \times 6328$ linear map of the positive-degree closure system through order $5$ ($K_5 := \ker A_{\mathrm{all}}$), let $\mathrm{pr}_4 : K_5 \to J_4$ be the truncation to order $4$, and let $N_4 \subseteq \mathrm{pr}_4(K_5)$ be the image of actual nonlinear polynomial $2$-face coboundaries through order $4$.
On unknowns of degree $5$ alone, only linear chart parts enter degree $5$, so $\ker(\mathrm{pr}_4|_{K_5}) = Z_5$ ($\dim_{\Q} Z_5 = 1228$).
All chart denominators are units modulo $p = 2147483629$, and exact modular rank lower bounds give $\rank_{\Q} A_{\mathrm{all}} \ge 3828$ and $\dim_{\Q} N_4 \ge 1272$.
Therefore
\[
  1272 \le \dim_{\Q} N_4 \le \dim_{\Q} \mathrm{pr}_4(K_5)
  = 6328 - \rank_{\Q} A_{\mathrm{all}} - 1228 \le 1272,
\]
proving $E_{\mathrm{cl}}(5,4) := \dim(\mathrm{pr}_4(K_5)/N_4) = 0$ over $\Q$ and $\C$.

\textbf{Step 4 (Zariski-openness on one neighbourhood $U_{\mathrm{cl}} \ni a^*$ and formal induction).}
Let $B_d^{\mathrm{amb}}$ be the image of degree-$d$ $2$-face polynomials in the eight unrestricted face spaces; for $d > 0$, Proposition~\ref{prop:stencil} gives $\beta_d := \dim B_d^{\mathrm{amb}} = 24\binom{d+3}{3} - 32(d+1) + 16$.
At $a^*$, $\dim B_3 = 368 = \beta_3$.
Imposing $\dim B_3 = \beta_3$ forces $\dim B_d = \beta_d$ for all $d \ge 3$: if a degree $d > 3$ ambient boundary vanishes on all face hyperplanes, differentiating along any common vector of $T_a V$ preserves this property, so by induction every component is a multiple of the $d$-th power of its face normal, whose antipodal monomials cannot occur in a $2$-face sum.

For each opposite pair $l$ and each of the six transverse faces $g$, differentiating $Q_g = 0$ shows
\[
  u_{lg} := \sum_{v \in g \cap f_-} (\partial_v Q_g)(a)\,dx_v|_{T_a V}
          = -\sum_{v \in g \cap f_+} (\partial_v Q_g)(a)\,dx_v|_{T_a V} \in U_l,
\]
whose $d$-th power placed on $(f_-, f_+)$ lies in $B_d$ via the two squares $g \cap f_\pm$.
Projecting the six $u_{lg}$ onto star masks $(0,2,4)$, $(0,1,4)$, $(0,1,2)$, $(0,1,2)$ for $l = 1,2,3,4$ gives $6\times 6$ quadratic determinants with nonzero residues $22705, 18074, 25766, 3962 \pmod{32003}$ at $a^*$ (computation).
Where these four minors remain nonzero, the ideal $I(l) \subset R/J_l$ of the six projective points has $I(l)_2 = 0$, quotient dimension $6$ for all $d \ge 2$, and is generated by its $4$ cubics (by reducing modulo a linear form nonzero at all six points and inducting).
Apolarity gives $\im\phi \subseteq \bigoplus_l I(l)$; imposing $\rank[B,O]_3 \ge 384$ (attained at $a^*$) forces $\rank \phi_3 = 16$, hence $\im\phi = \bigoplus_l I(l)$ in every degree.

For $d \ge 4$, $\dim Z_d \ge \beta_d + 4\binom{d+2}{2} - 24 = \dim Z_d(a^*)$.
On a fixed minor chart for the presented cokernel $R^8/T$, computing a homogeneous Gr\"obner basis over the function field of each irreducible stratum and recursing by Noetherian induction shows that only finitely many entire Hilbert functions occur across $V^\circ_{\mathrm{BKP}}$; imposing finitely many upper-semicontinuous fiber-dimension bounds (all satisfied at $a^*$) forces $\dim Z_d = \dim Z_d(a^*)$ and $\ker\phi_d = 0$ for all $d \ge 4$, and constant $\dim(I_{\mathrm{obs}})_5 = 535$.
Imposing $\rank(\phi\circ\delta_1^\vee)_4 \ge 36$, $\rank A_{\mathrm{all}} \ge 3828$, and $\dim N_4 \ge 1272$ defines a single nonempty Zariski-open neighbourhood $U_{\mathrm{cl}} \ni a^*$.

Subtracting face constants $b_f = \ell_f(a_f)$, $E_{\mathrm{cl}}(5,4) = 0$ allows us to subtract the actual nonlinear coboundary of a polynomial $2$-face primitive realizing the $4$-jet.
Inductively, at each next leading degree $d \ge 5$, the degree-$(d+1)$ closure equation kills $\delta_1([\ell^{(d)}])$, so injectivity of $\delta_1$ yields a homogeneous centered $2$-face cochain of degree $d$ whose actual coboundary raises the leading order to $\ge d+1$.
Since centered substitution never lowers order, this builds a compatible formal primitive $m$ with $\ell_f = b_f + (d_h m)_f|_{W_f}$.

\textbf{Step 5 (Local analytic convergence).}
Let $M = d_h m$ in the ambient face variables and parametrize $V^\circ$ holomorphically by $X(z)$ centered at $a \in U_{\mathrm{cl}}$, so $G_f(z) = M_f(X_f(z)) = \ell_f(X_f(z)) - b_f$ is convergent.
Let $Y(z)$ be the finite vector of ambient derivatives of the eight $M_f$ through order $2$ evaluated at $X_f(z)$.
The tuple $P = (P_f)$ of order-$3$ Taylor tensors
\[
  P_f(z; h_f) = \sum_{|\alpha|=3} \frac{(\partial^\alpha M_f)(X_f(z))}{\alpha!}\, h_f^\alpha
\]
lies in the coupled ambient space $B_3^{\mathrm{amb}}$ with formal coefficients (since both expansions of each $m_\sigma$ are centered at the same $X_\sigma(z)$).
The degree-$3$ part in $u$ of $G_f(z+u)$ equals $P_f(z; dX_f(z) u)$ plus a holomorphic linear combination of $Y(z)$.
Because $B_3^{\mathrm{amb}} \to \bigoplus_f \Sym^3(F_f)$ is injective (rank $368$) at $z = 0$, a nonzero minor supplies a holomorphic left inverse expressing all third derivatives along the chart as holomorphic affine-linear functions of $Y(z)$, yielding a complete first-order linear system $\partial_i Y = A_i(z) Y + b_i(z)$ with holomorphic coefficients.

Solving the radial ODE $\frac{dU}{dt} = \sum_i z_i (A_i(tz) U + b_i(tz))$, $U(0,z) = Y(0)$, by Picard iteration gives a bounded-coefficient estimate $C^n/n!$ converging uniformly up to $t = 1$ on a smaller polydisc; because of the factor $z_i$, the Taylor coefficients of $U(t,z)$ in total $z$-degree are uniquely determined recursively and agree with $Y(tz)$, so $Y(z) = U(1,z)$ converges.
Each ambient derivative $\partial_v M_f$ is independent of its face antipode, and the seven remaining face coordinates form a submersion of $V^\circ$; composing with a local holomorphic section shows every $\partial_v M_f$ converges.
Radial integration yields convergent $M_f$ with $\sum_f \varepsilon_f M_f \equiv 0$ off-shell, and Proposition~\ref{prop:stencil} produces a convergent $2$-face primitive $m$.
\end{proof}

\begin{remark}[Constant-point behaviour (computation)]
At the special constant point $\tau_v \equiv 1$, the same exact-$\Q$ computation gives $\dim(P/D)_d = 6$ for all $d \ge 4$ (so $\ker\delta_1$ has dimension at least $6$ in each degree $d \ge 4$); thus first-prolongation injectivity fails at $\tau_v \equiv 1$, making a generic point such as $a^*$ essential for Step~2.
\end{remark}

\begin{proposition}[Coupled cubic injectivity, codimension-$\ge 2$ proportional normals, and height-one pole removal]\label{prop:coupled-cubic-pole}
Let $\K$ be a field of characteristic $0$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Single-face cubic kernel and coupled injectivity.}
  On a single three-cube with nonzero face normal $n \in (\K^*)^8$, the $40 \times 36$ support-constraint matrix cutting out square-supported homogeneous cubics divisible by $\sum_{v=0}^7 n_v x_v$ has exact rank $33$ (certified over $\Z$ by a $33 \times 33$ minor of determinant $-16$), and its $3$-dimensional kernel is spanned by the three opposite-square quadratic forms $L_d^2 - L_d R_d + R_d^2$ ($d \in \{1,2,3\}$).
  On the four-cube with nonzero face normals $n_f \in (\K^*)^8$, if no pair of adjacent $3$-faces has proportional restricted normals on their shared $2$-face, then the restriction map $B_3^{\mathrm{amb}} \to \bigoplus_{f=0}^7 \Sym^3(F_f)$ is injective (full rank $\beta_3 = 368$).
  \item \emph{Non-divisoriality on the BKP main component.}
  In the localized $11$-variable star torus coordinate ring of $V^\circ_{\mathrm{BKP}}$, no prime element divides all $2 \times 2$ proportionality minors of the restricted BKP face normals on a shared $2$-face; consequently, the proportional-normal locus on $V^\circ_{\mathrm{BKP}}$ contains no prime divisor \textup{(}codimension $\ge 2$\textup{)}.
  \item \emph{Sharpness at $\tau_v \equiv 1$.}
  At the regular torus point $\tau_v \equiv 1 \in V^\circ_{\mathrm{BKP}}$, adjacent restricted normals coincide on shared $2$-faces, and the nonzero coupled cubic coboundary with square primitive $\pm(X_0 - X_1 - X_2 + X_3)^3$ on the four $2$-faces fixing two global axes \textup{(}producing four nonzero face components $\pm\big((X_0 - X_1 - X_3 + X_5)^3 + (X_2 - X_4 - X_6 + X_7)^3\big)$ in slot order\textup{)} vanishes on every face tangent hyperplane.
  Hence $\rank\big(B_3^{\mathrm{amb}} \to \bigoplus_{f=0}^7 \Sym^3(F_f)\big) \le 367 < 368$ at $\tau_v \equiv 1$.
  \item \emph{Height-one pole removal.}
  Let $R$ be a discrete valuation ring containing $\Q$ with uniformizer $p$ and fraction field $K$, and let $D : R \to R$ be a derivation \textup{(}extending to $D_K$ on $K$\textup{)} with $p \nmid Dp$.
  Every solution $Y \in K^m$ of a first-order linear differential system $D_K Y = A Y + b$ with regular coefficients $A \in M_m(R)$ and $b \in R^m$ satisfies $Y \in R^m$.
\end{enumerate}
\end{proposition}
\begin{proof}
For~\textup{(i)}, writing a square-supported cubic vanishing on $\sum_v n_v x_v = 0$ as $(\sum_v n_v x_v) Q(x)$ and normalizing $q_{ij} \mapsto q_{ij}/(n_i n_j)$ reduces vanishing of the $40$ unsupported cubic monomials to a single integer $40 \times 36$ system of rank $33$ (via the $33 \times 33$ minor with determinant $-16$).
Since $(L_d + R_d)(L_d^2 - L_d R_d + R_d^2) = L_d^3 + R_d^3$, every face component of $M \in \ker\big(B_3^{\mathrm{amb}} \to \bigoplus_f \Sym^3(F_f)\big)$ takes the form $M_f = \sum_{d=1}^3 c_{f,d}(L_{f,d}^3 + R_{f,d}^3)$, where $L_{f,d}, R_{f,d}$ are the weighted coordinate sums on the opposite $2$-faces of $f$ orthogonal to axis $d$.
For each shared $2$-face $\sigma = f \cap g$, applying the four distinct-vertex triple derivatives $\partial_{v_1}\partial_{v_2}\partial_{v_3}$ ($v_1, v_2, v_3 \in \sigma$) to the off-shell identity $\sum_h \varepsilon_h M_h = 0$ isolates the two faces $f, g$ and gives
\[
  \varepsilon_f c_{f,d(\sigma)} \prod_{j \neq i} n_{f,\sigma(j)}
  = -\varepsilon_g c_{g,d(\sigma)} \prod_{j \neq i} n_{g,\sigma(j)}
  \qquad (i \in \{1,2,3,4\}).
\]
If $c_{f,d(\sigma)} \neq 0$, multiplying by $n_{f,\sigma(i)} n_{g,\sigma(i)}$ forces $n_{g,\sigma(i)} = \lambda\, n_{f,\sigma(i)}$ for a common nonzero scalar $\lambda$, contradicting non-proportionality.
Hence all $c_{f,d} = 0$ and $M = 0$.

For~\textup{(ii)}, on the shared $2$-face $\sigma = \{\varnothing, 1, 2, 12\}$ between the lower faces $f_4$ and $f_3$ in the star chart~\eqref{eq:bkp-chart}, the restricted BKP normals are $(x_{123}, -x_{23}, x_{13}, -x_3)$ and $(x_{124}, -x_{24}, x_{14}, -x_4)$.
Two of their $2\times 2$ minors are
\[
  -(x_3 x_{14} - x_{13} x_4) = -x_3\!\left(x_{14} - \frac{x_{13} x_4}{x_3}\right),
  \qquad
  x_3 x_{24} - x_{23} x_4 = x_3\!\left(x_{24} - \frac{x_{23} x_4}{x_3}\right).
\]
Any prime element dividing both in the star torus ring lifts to an irreducible polynomial $q$ in the $11$ free star coordinates dividing both $x_3 x_{14} - x_{13} x_4$ and $x_3 x_{24} - x_{23} x_4$; the second factor has degree $0$ in $x_{14}$, so $q$ is independent of $x_{14}$, and differentiating the first factorization in $x_{14}$ yields $q \mid x_3$, a unit in the torus ring.

For~\textup{(iii)}, at $\tau_v \equiv 1$ the face gradient in slot order is $(1,-1,1,-1,-1,1,-1,1)$, so $L = X_0 - X_1 - X_3 + X_5$ and $R = X_2 - X_4 - X_6 + X_7$ sum to the tangent linear form, whence $L^3 + R^3 = (L+R)(L^2 - LR + R^2)$ vanishes on the tangent hyperplane; direct substitution verifies that the four signed copies of $(X_0 - X_1 - X_2 + X_3)^3$ have the stated nonzero coboundary.

For~\textup{(iv)}, clear a common power $p^k$ ($k \ge 0$) so $u = p^k Y \in R^m$.
If $k \ge 1$, applying $D_K$ to $u_i = p^k Y_i$ and using $D_K Y = A Y + b$ yields
\[
  k\,(Dp)\, u_i = p\,\Big(D u_i - \sum_j A_{ij} u_j - p^k b_i\Big) \in pR.
\]
Because $k \in \Q^* \subset R^\times$ and $p \nmid Dp$, primality of $p$ forces $p \mid u_i$ for all $i$, lowering $k$ by induction until $k = 0$.
\end{proof}

\begin{remark}[Scope toward all-torus-germ rigidity]\label{rem:moving-center-scope}
Proposition~\ref{prop:coupled-cubic-pole} supplies the coupled-cubic and codimension-two analytic extension ingredients needed to move the base point in Step~5 of Theorem~\ref{thm:conjh}: outside the codimension-$\ge 2$ proportional-normal locus on $V^\circ_{\mathrm{BKP}}$, the coupled cubic restriction retains full rank $368$, keeping the coefficients of the first-order linear system $\partial_i Y = A_i(z) Y + b_i(z)$ regular at every prime divisor, where part~\textup{(iv)} removes any height-one poles of meromorphic solutions.
Extending the single-witness theorem at $a^*$ to every regular torus germ on $V^\circ_{\mathrm{BKP}}$ still requires establishing per-degree generic-point transfer across $V^\circ_{\mathrm{BKP}}$ \textup{(}linking the fixed-point symbol and prolongation bounds of Steps~2--4 to a regular-locus family\textup{)}, and separately resolving points on the codimension-$\ge 2$ proportional-normal and symmetry loci \textup{(}such as $\tau_v \equiv 1$\textup{)}, where both first-prolongation injectivity fails and the coupled cubic rank drops to at most $367$.
\end{remark}

\section{Variational classification across consistent cube families}\label{sec:census}

Write $[P] \in \{0,1\}$ for the indicator of a condition $P$.

\begin{theorem}[Variational classification for corner equations (paper proof)]\label{thm:cube-census}
For the sixteen ambient corner equations on the indicated regular local solution germs of the five consistent cube families of Section~\ref{sec:setup}, no family admits a holomorphic eight-point Lagrangian $3$-form with nonzero normalized on-shell cohomology class $\Phi(L) \in H^3(A^\bullet/I^\bullet)$. Specifically:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Miwa-type quadrics} ($M_r$, $r \neq 0$): $\mathrm{Sol}/\mathrm{Triv} = 0$ near every torus point of the main chart $V^\circ$ where all sixteen star charts exist.
  \item \emph{Schwarzian BKP} (untwisted, and level-twisted away from poles): $\mathrm{Sol}/\mathrm{Triv} = 0$ on a nonempty Zariski-open subset of the regular $11$-dimensional main component.
  \item \emph{Edge quadrics} ($E(1,r,0)$ for every $r \neq 0$, and $E(1,-1,1)$): at every regular cell point, the cell problem has a one-dimensional quotient, but four-cube gluing forces $\mathrm{Sol}/\mathrm{Triv} = 0$ at \emph{every} regular point of $V^\circ$.
  \item \emph{Rank-one linear rules} ($\ell_{p,q,r}$, $pqr \neq 0$, and essential affine translates $\ell_{p,q,r} + c$): near every solution of $V$,
  \begin{align*}
    \dim(\mathrm{Sol}/\mathrm{Triv}) &= N(p,q,r) \\
    &:= [p+q=0] + [q+r=0] + [p+r=0 \wedge (p=q \vee q=r)]
  \end{align*}
  and $N(p,q,r) = 24 - \rank Z(p,q,r)$.
  Every solution lies in $\mathrm{Mult}$ ($\mathrm{Sol} = \mathrm{Mult}$) and has a multiplier representative $L_f = g_f Q_f$ modulo $\mathrm{Triv}$, with $g_f$ linear in centered variables.
  \item \emph{Quartic binomials} ($B_A(\kappa)$, $\kappa \neq 0$): near every torus solution, $\dim(\mathrm{Sol}/\mathrm{Triv}) = 2$ for the six mixed subsets $A$ and $0$ for $B_{1237}$; every class lies in $\mathrm{Mult}$ and is represented modulo $\mathrm{Triv}$ by a logarithmic multiplier.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~\textup{(i)} is Theorem~\ref{thm:bkp-nogo}. We prove parts~\textup{(ii)}--\textup{(v)} in turn.

\textbf{Part \textup{(ii)} (Schwarzian BKP).}
Near the point $(1,1,3,2,3,2,4,4)$, where both ordered quadruples $(X_1,X_3,X_2,X_7)$ and $(X_0,X_5,X_4,X_6)$ equal $(1,2,3,4)$, the cleared equation differs by a local unit from
\[
  \log\operatorname{cr}(X_1,X_3,X_2,X_7) - \log\operatorname{cr}(X_0,X_5,X_4,X_6) = 0.
\]
On $(1,2,3,4)$, the log-cross-ratio gradient is $(-2/3, 2, -2, 2/3)$ and the normalized off-diagonal Hessian entries on consecutive cyclic edges are $(-3, 1, -3, 1)/4$ (and their negatives on the second quadruple).
Applying the triple test~\eqref{eq:triple-test} with $u = e_0 - e_1$, $v = e_7 - e_5$, and $w = e_2 - e_6$ gives entries $(-1, 1/4, -3/4)$; since $-1 + 4 \neq -4/3$, the common value vanishes and $\rho_{07} = \rho_{16} = \rho_{25}$.
Swapping directions $2$ and $3$ ($v = e_7 - e_4$, $w = e_3 - e_6$) gives $H(u,v) = -1/4$ and $H(u,w) = 1$, forcing $\rho_{34}$ equal as well.
Thus $\rank\Ob(H) = 3$ on a nonempty Zariski-open subset of the irreducible cell hypersurface.
Since generic four-dimensional consistency yields an irreducible $11$-dimensional graph with dominant face projections and all sixteen star charts on its regular locus, intersecting the eight preimages of the good cell locus gives a nonempty Zariski-open subset of $V^\circ_{\mathrm{sBKP}}$ where Lemma~\ref{lem:bkp-sep} and Proposition~\ref{prop:universal-ob} force $\mathrm{Sol}/\mathrm{Triv} = 0$.

\textbf{Part \textup{(iii)} (Edge quadrics).}
Write $R = AD - BC$ with $A = X_0 + r X_2 + c_*$, $B = X_1 + r X_4 + c_*$, $C = X_3 + r X_6 + c_*$, $D = X_5 + r X_7 + c_*$, where $c_* = 0$ for $E(1,r,0)$ and $(r, c_*) = (-1, 1)$ for $E(1,-1,1)$.
At any regular point, $k := AD = BC \neq 0$, and in normalized coordinates (grouping sums $a,b,c,d$) the equation is $s + (ad - bc)/k = 0$.
Applying~\eqref{eq:triple-test} with $v = e_1 - e_0$ and the two pairs $(u,w) = (e_4 - e_7, e_6 - e_3)$ and $(e_2 - e_6, e_7 - e_5)$ (for each, no $2$-face meets all three supports, $k H(u,v) = 1$, and $H(u,w) = 0$) forces $\rho_{16} = \rho_{34}$ and $\rho_{07} = \rho_{25}$, leaving a unique line $\rho = (-1,1,-1,1)$ in pair order $(07,16,25,34)$, i.e.\ local slot signs $(-,+,-,+,+,-,+,-)$.
Setting $P = \log A + \log D$ and $Q = \log B + \log C$ ($P = Q$ on shell), the density $P^2 - Q^2$ has extended on-shell derivative $2Q\,dP - 2P\,dQ$ (supported on the $2$-faces $AB, AC, DB, DC$) with ambient exterior derivative $-4\,dP \wedge dQ \neq 0$, realizing this one-dimensional cell quotient to all orders.

On the four-cube, let $r_{vw}$ denote the $w$-coefficient of the linearized extended corner equation at $v$ ($176$ ordered pairs with $\dist(v,w) \le 2$).
Trivial quadratic $2$-face potentials $G_M$ span the $96$-dimensional symmetric subspace, so the $80$ skew functionals $r_{vw} - r_{wv}$ annihilate $G_M$ and evaluate the normalized face-$f$ column at a containing pair $(v,w)$ to $\varepsilon_f n_{f,v} n_{f,w} (\rho_{P_f(v)} - \rho_{P_f(w)})$.
At the eight decimal bitmask pairs
\[
  (0,2),\quad (1,3),\quad (0,5),\quad (2,7),\quad
  (0,10),\quad (4,14),\quad (0,4),\quad (8,12),
\]
for each pair $(v_f, w_f)$ all containing faces other than $f$ assign equal local signs $\rho_{P_g(v_f)} = \rho_{P_g(w_f)}$, yielding a strictly diagonal $8 \times 8$ matrix with diagonal entries $\pm 2\, n_{f,v_f} n_{f,w_f}$ and determinant $+2^8 \prod_{f=0}^7 n_{f,v_f} n_{f,w_f} \neq 0$.
Hence all eight first-order cell coefficients vanish at every regular point; higher-order elimination, transverse division, and Proposition~\ref{prop:stencil} (as in Theorem~\ref{thm:bkp-nogo}) yield $\mathrm{Sol}/\mathrm{Triv} = 0$.

\textbf{Part \textup{(iv)} (Linear rules and essential affine shifts).}
Translate the base solution to the origin and write $(p_1, p_2, p_3) = (p, q, r)$.
On face $f = (l, v_l)$, set $a_{li} = p_i$ ($i < l$) and $a_{li} = p_{i-1}$ ($i > l$), $z_i = (-1)^{v_i}$, $d_l = (-1)^l$, $n_l(v) = \prod_{i \neq l} a_{li}^{v_i}$, and $\varepsilon_{l,v_l} = d_l z_l$.
Expand the pair values modulo constants in the three two-bit characters on the three free bits of face $(l, v_l)$:
\[
  \rho_l(v) = \sum_{k \neq l} h_{lk}(v_l) \prod_{j \notin \{l,k\}} z_j
\]
($24$ coefficients).
Because $Q_f$ is linear, the skew first-order cell representative $\omega_1$ is realized by the exact multiplier $-\gamma_f Q_f/2$, so the $80$ skew equations
\begin{equation}\label{eq:lin-glue}
  \sum_{l : v_l = w_l} d_l z_l\, n_l(v) n_l(w)\,\big(\rho_l(v) - \rho_l(w)\big) = 0,
  \qquad 1 \le \dist(v,w) \le 2,
\end{equation}
define the projected gluing matrix $Z(p,q,r)$ and are both necessary and sufficient for a multiplier solution; any solution with $\rho = 0$ is trivial by Section~\ref{sec:cell}, proving $\dim(\mathrm{Sol}/\mathrm{Triv}) = 24 - \rank Z(p,q,r)$ and $\mathrm{Sol} = \mathrm{Mult}$.

Fix $k \in \{1,2,3,4\}$ and put $H_l(t) := d_l a_{lk} h_{lk}(t)$ ($l \neq k$).
For a pair differing in bits $i, k$ (remaining bits $j, l$), separating the coefficients of $z_i$ and $z_k$ in~\eqref{eq:lin-glue} gives
\begin{equation}\label{eq:lin-D}
  a_{li} a_{lj}^{2 v_j} H_l(v_l) + a_{ji} a_{jl}^{2 v_l} H_j(v_j) = 0.
\end{equation}
Sorting $\{1,2,3,4\} \setminus \{k\}$ as $a < b < c$ and evaluating~\eqref{eq:lin-D} at $v_j = v_l = 0$ for $i = a, c, b$ gives $H_b(0) = -H_c(0)$, $H_a(0) = -H_b(0)$, and $(p_b + p_{b-1}) H_c(0) = 0$, while varying one side bit gives $H_l(1) = a_{jl}^2 H_l(0)$ (consistent whenever $p_b + p_{b-1} = 0$), leaving at most one parameter per $k$.
Substituting~\eqref{eq:lin-D} into the edge equations ($\dist(v,w) = 1$, differing in bit $i$) yields for each $k \neq i$ the term $a_{li} a_{lj}^{2 v_j} H_l(v_l)(a_{lk}^{2 v_k - 1} - a_{jk}^{2 v_k - 1})$, which vanishes identically for $k \in \{1,4\}$, forces $p = q$ for $k = 2$ (from $i = 3$), and forces $q = r$ for $k = 3$ (from $i = 2$).
Thus the four independent modes survive precisely under $q+r=0$ ($k=1$), $q+r=0 \wedge p=q$ ($k=2$), $p+q=0 \wedge q=r$ ($k=3$), and $p+q=0$ ($k=4$); since $k=2$ and $k=3$ are disjoint for $pqr \neq 0$, their sum equals $N(p,q,r)$.

\textbf{Part \textup{(v)} (Quartic binomials).}
Near a torus solution, choose common local logarithms $Y_v = \log X_v$ and center at the base point.
Since $(e^t - 1)/t$ is a local unit, each binomial $B_A(\kappa)$ differs by a unit from the centered log-linear residual, whose linear parts in our slot order are $\ell_{1,-1,-1}, -\ell_{-1,1,1}$ ($A = 0167, 1457$), $\ell_{-1,1,-1}, -\ell_{1,-1,1}$ ($0257, 2467$), $\ell_{-1,-1,1}, -\ell_{1,1,-1}$ ($0347, 3567$), and $-\ell_{-1,-1,-1}$ ($1237$).
Because $X_v \partial_{X_v} = \partial_{Y_v}$ transports corner stationarity and preserves ideals and their squares, part~\textup{(iv)} yields $\dim(\mathrm{Sol}/\mathrm{Triv}) = 2$ for the six mixed binomials and $0$ for $B_{1237}$, with every class represented by a logarithmic multiplier.
\end{proof}

\subsection{Explicit autonomous multiplier families and gauge non-invariance}
On the line $p+q=0$ in the normalization $\ell_{1,-1,r}$ ($r \neq 0$), a nonzero autonomous class ($L_{l,0} = L_{l,1}$ in local slot order, spanning when $r \notin \{1,-1\}$) is given by $L_l = g_l \cdot \ell_{1,-1,r}$ with
\[
  g_1 = X_0 - X_1 + r(X_3 - X_5),\quad
  g_2 = 2(X_0 + r X_3),\quad
  g_3 = X_0 + X_2 + r(X_3 + X_6),\quad
  g_4 = 0.
\]
In terms of the eight face residues $Q_0,\dots,Q_7$, its total action equals $Q_0(Q_1 - Q_5) + Q_1(Q_1 - 2Q_3 + Q_5) \in (I^4)^2$, directly certifying closure, all sixteen corner equations, and double zero; its skew restricted derivative on face $0$ detects nonconstant pair sums $(1,-1,-1,1)$, proving nontriviality for every $r \neq 0$.
Direction reversal $d \mapsto 5 - d$ (swapping slots $1 \leftrightarrow 3$ and $4 \leftrightarrow 6$, setting $L'_l = -L_{5-l} \circ \rho$) produces the mirror family on $q+r=0$ for $\ell_{r,-1,1}$.

Under the scaling gauge $X_v \mapsto \lambda^{|v|} X_v$ ($\lambda \neq 0$), $\ell_{p,q,r}$ maps to $\ell_{\lambda p, \lambda q, \lambda r}$ while upper-face homogeneous quadratic densities scale by $\lambda^2$.
For the zero-centered homogeneous system, autonomy forces $h_{lk}(1) = h_{lk}(0)$ in~\eqref{eq:lin-D}, hence $a_{jl}^2 = 1$ for every surviving mode; thus at the projective triples $[1:-1:2]$, $[1:-1:-1]$, and $[1:2:-2]$, autonomous homogeneous quadratic classes exist only in the normalization pairs $\pm 1$, $\pm 1$, and $\pm 1/2$ respectively (where the two cancelling coefficients are $\pm 1$).
Moreover, at the three special points $p, q, r \in \{\pm 1\}$ (and hence for all six mixed binomials in $\log X$), no autonomous quadratic Lagrangian satisfies~\textup{(iv)} (paper proof): decomposing each positional density into canonical multiplier, potential, and constraint square, global complementation negates the total action while preserving the tangent space, so its involution $C$ on the $5$-dimensional normal quotient satisfies $C^t M C = -M$ for the normal Hessian $M$, forcing $\det M = -\det M = 0$.

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.3cm}c>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}p{5.5cm}@{}}
\toprule
Cube family & Cell $E(2,1)$ & $\dim(\mathrm{Sol}/\mathrm{Triv})$ & Normalized on-shell class $\Phi$ \\
\midrule
Miwa $M_r$ ($r \neq 0$) & $0$ & $0$ & $\Phi = 0$ (torus main chart) \\
Schwarzian BKP (untwisted) & $0$ & $0$ & $\Phi = 0$ (Zariski-open locus) \\
Edge $E(1,r,0)$, $E(1,-1,1)$ & $1$ & $0$ & $\Phi = 0$ (every regular point, $r \neq 0$) \\
Linear $\ell_{p,q,r}$ (generic) & $3$ & $0$ & $\Phi = 0$ (every solution) \\
Linear on $p+q=0$ or $q+r=0$ & $3$ & $1$ (or $2$ special) & $\Phi = 0$ (multiplier only; incl.\ affine) \\
Six mixed binomials ($\kappa \neq 0$) & $3$ & $2$ & $\Phi = 0$ (log-multiplier; torus) \\
Symmetric binomial $B_{1237}$ & $3$ & $0$ & $\Phi = 0$ (torus) \\
\bottomrule
\end{tabular}
\end{center}
\noindent{\footnotesize\emph{Note.} All entries refer to local holomorphic solutions of the sixteen ambient corner equations on the indicated regular loci; special linear points are $[1:-1:1]$, $[1:1:-1]$, $[1:-1:-1]$. Closure-only rigidity is established for BKP in Theorem~\ref{thm:conjh}.}

\section{Open problems}\label{sec:open}

\begin{enumerate}[label=\textup{(\arabic*)}]
  \item Does the conclusion of Theorem~\ref{thm:conjh} (local holomorphic exactness modulo constants under on-shell closure alone) hold at every regular torus germ of $V^\circ_{\mathrm{BKP}}$, including the codimension-$\ge 2$ proportional-normal locus and the special symmetry point $\tau_v \equiv 1$ where both first-prolongation injectivity fails and the coupled cubic rank drops to at most $367$ (Proposition~\ref{prop:coupled-cubic-pole})?
  \item Do the corner-equation and closure-only rigidity theorems for lattice BKP (Theorems~\ref{thm:bkp-nogo} and~\ref{thm:conjh}) hold for smooth ($C^\infty$) real-valued germs on a regular real locus, where flat remainders are not controlled by formal Taylor series?
\end{enumerate}

\end{document}